\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{url}

\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={The invariant subspaces of a typical compact operator},pdfauthor={Tejasvi Singh Tomar}}

\newcommand{\C}{\mathbb{C}}

\newcommand{\N}{\mathbb{N}}
\newcommand{\HH}{\mathcal{H}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\cX}{\mathcal{X}}
\newcommand{\NN}{\mathcal{N}}
\newcommand{\ip}[2]{\langle #1, #2\rangle}
\DeclareMathOperator{\Lat}{Lat}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\spn}{span}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{question}[theorem]{Question}
\newtheorem{mainthm}{Theorem}

\numberwithin{equation}{section}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title{The invariant subspaces of a typical compact operator}
\author{Tejasvi Singh Tomar}
\date{}

\begin{document}

\begin{abstract}
We determine the lattice $\Lat T$ of the closed invariant subspaces of a typical compact operator $T$, in the sense of Baire category and for the operator norm, on the spaces $\ell^p$ and $L^p[0,1]$ with $1<p<\infty$, and in particular on separable infinite-dimensional Hilbert spaces. For a typical compact quasinilpotent operator $\Lat T$ is isomorphic to the interval $[0,1]$, as for the Volterra operator. A typical compact operator has simple eigenvalues, and its closed invariant subspaces are exactly the closed linear spans of sets of eigenvectors; so $\Lat T$ is isomorphic to the lattice of all subsets of $\N$. These two results are also true for $p=1$ and for $c_0$. For compact operators with prescribed nonzero eigenvalues of prescribed multiplicities the typical lattice is a product of finite chains, one for each of these eigenvalues, and of $[0,1]$ if their number is finite. A typical pair of compact operators has no common nontrivial closed invariant subspace, and the same holds for a typical pair of compact quasinilpotent operators. We also show that for a typical positive compact quasinilpotent operator on $L^p[0,1]$ all closed invariant subspaces are bands, and that a typical Volterra integral operator with a square integrable kernel has the same closed invariant subspaces as the Volterra operator. The proofs use weak compactness and the density of the nilpotent operators of finite rank in the set of all compact quasinilpotent operators. We also prove that on $L^p[0,1]$ the operators that are similar to the Volterra operator are dense in this set; for $p=2$ this is a theorem of Herrero.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Let $X$ be a separable infinite-dimensional complex Banach space, let $\cB(X)$ be the algebra of all bounded operators on $X$, and let $\cK(X)$ be the Banach space of all compact operators on $X$ with the operator norm. For $T\in\cB(X)$ let $\Lat T$ be the lattice of the closed subspaces of $X$ that are invariant under $T$, ordered by inclusion. By a theorem of Aronszajn and Smith \cite{AS54}, which goes back to von Neumann for Hilbert spaces, every compact operator has a nontrivial closed invariant subspace, that is, one different from $0$ and $X$. What does $\Lat T$ look like for most compact operators $T$?

We use Baire category. Let $\cX$ be a complete metric space. A property is \emph{typical} in $\cX$ if the set of the elements of $\cX$ that have it contains a dense $G_\delta$ set; we also say that a typical element of $\cX$ has the property. By Baire's theorem countably many typical properties are typical together. Typical properties of contractions on Hilbert spaces and on the spaces $\ell^p$, mainly for topologies that are weaker than the norm topology, have been studied by Eisner and M\'atrai \cite{EM13}, by Grivaux, Matheron and Menet \cite{GMM21b,GMM21a,GMM26} and by Gillet \cite{Gil25}; in \cite{Gil25,GMM21a} the main subject is the existence of nontrivial closed invariant subspaces. For the norm topology and a separable Hilbert space, Halmos \cite{Hal68} proved that a typical operator $T$ has no nontrivial closed subspace that is invariant under $T$ and $T^*$, Fong \cite{Fon87} proved that a typical normal operator is diagonal, and Herrero \cite{Her88b,Her88} studied typical quasitriangular, biquasitriangular and quasidiagonal operators; see also \cite{Her78a} for quasinilpotent operators and \cite[Section~7]{EM13}. By \cite[Theorem~2]{Her88}, for a typical biquasitriangular operator $T$ the eigenspaces for the isolated points of the spectrum with a Riesz projection of finite rank have dimension $1$ and span a dense subspace, and the same is true for $T^*$. We are not aware of earlier results on the invariant subspaces of typical compact operators.

An operator is \emph{quasinilpotent} if its spectrum is $\{0\}$. Let $\cQ(X)$ be the set of all compact quasinilpotent operators on $X$. It is a closed subset of $\cK(X)$ (Lemma~\ref{lem:klambda}), and so it is a complete metric space. The best known element of $\cQ(L^p[0,1])$ is the Volterra operator $(Vf)(t)=\int_0^tf(r)\,dr$, whose closed invariant subspaces are the spaces
\begin{equation}\label{eq:volterra}
\{f\in L^p[0,1]:f=0\text{ a.e.\ on }[0,s]\},\qquad0\le s\le1;
\end{equation}
see \cite{Don57,RR73} for $p=2$; the proof that uses Titchmarsh's theorem on the supports of convolutions works for all $p$. So $\Lat V$ is isomorphic to $[0,1]$. Here and below, an isomorphism of lattices is an isomorphism of ordered sets.

\begin{mainthm}\label{thmA}
Let $X$ be one of the spaces $\ell^p$ and $L^p[0,1]$ with $1\le p<\infty$, or $c_0$. For a typical compact quasinilpotent operator $T$ on $X$ the lattice $\Lat T$ is isomorphic to $[0,1]$. If $1<p<\infty$, then the set of all $T\in\cQ(X)$ with this property is a dense $G_\delta$ subset of $\cQ(X)$.
\end{mainthm}

For $p=2$ this is a statement about all separable infinite-dimensional Hilbert spaces. On $L^p[0,1]$ all operators that are similar to the Volterra operator have the property in the theorem, and we show that they are dense in $\cQ(L^p[0,1])$; see Proposition~\ref{prop:dense}. For $p=2$ this is a theorem of Herrero \cite{Her78b}. On the other hand, for every $S\in\cQ(X)$ a typical element of $\cQ(X)$ is not similar to any multiple of $S$ (Proposition~\ref{prop:orbit}). So there are many different operators in Theorem~\ref{thmA}, and the theorem says that they cannot be distinguished by the ordered set of their invariant subspaces. By a theorem of Larson \cite{Lar85} we can say more for $p=2$: a typical compact quasinilpotent operator on a separable infinite-dimensional Hilbert space is similar to an operator on $L^2[0,1]$ whose closed invariant subspaces are exactly the spaces in~\eqref{eq:volterra}; see Corollary~\ref{cor:larson}.

\begin{mainthm}\label{thmB}
Let $X$ be as in Theorem~\textup{\ref{thmA}}. A typical compact operator $T$ on $X$ has the following properties. Its nonzero eigenvalues $\lambda_1,\lambda_2,\dots$ have the algebraic multiplicity $1$, and there are infinitely many of them. If $e_i$ is an eigenvector for $\lambda_i$, then $D\mapsto\overline{\spn}\{e_i:i\in D\}$ is an isomorphism of the lattice of all subsets of $\N$ onto $\Lat T$.
\end{mainthm}

In particular, a typical compact operator admits spectral synthesis: every closed invariant subspace is the closed linear span of eigenvectors. There are compact operators on Hilbert spaces whose eigenvectors span a dense subspace and that do not have this property; see \cite{Mar70}. The situation in Theorem~\ref{thmB} is entirely different from the one in Theorem~\ref{thmA}. The next theorem connects them. Let $\Lambda=(\lambda_n,m_n)_{n\in I}$ be a finite or infinite family, with $I=\{1,\dots,N\}$, $N\ge0$, or $I=\N$, where the $\lambda_n$ are pairwise different nonzero complex numbers, $\lambda_n\to0$ if $I=\N$, and the $m_n$ are positive integers. Let $\cK_\Lambda(X)$ be the set of all $T\in\cK(X)$ whose nonzero eigenvalues are the numbers $\lambda_n$, $n\in I$, with the algebraic multiplicities $m_n$. So $\cK_\Lambda(X)=\cQ(X)$ if $I=\emptyset$. We will see that $\cK_\Lambda(X)$ is closed in $\cK(X)$. For $m\ge1$ let $C_m$ be a chain with $m+1$ elements.

\begin{mainthm}\label{thmC}
Let $X$ be one of the spaces $\ell^p$ and $L^p[0,1]$ with $1<p<\infty$. For a typical operator $T$ in $\cK_\Lambda(X)$ the lattice $\Lat T$ is isomorphic to
\[
\prod_{n\in\N}C_{m_n}\ \text{ if }I=\N,\qquad\text{and to}\qquad C_{m_1}\times\dots\times C_{m_N}\times[0,1]\ \text{ if }I=\{1,\dots,N\}.
\]
\end{mainthm}

So a typical operator in $\cK_\Lambda(X)$ has a closed invariant subspace on which it is quasinilpotent and not $0$ if and only if the number of its nonzero eigenvalues is finite. The lattices in Theorem~\ref{thmC} are completely distributive; for the lattices of this kind that occur for compact operators see \cite{Tom26e}.

\begin{mainthm}\label{thmD}
Let $X$ be as in Theorem~\textup{\ref{thmC}}, and let each of the spaces $\cX_1$ and $\cX_2$ be $\cK(X)$ or one of the spaces $\cK_\Lambda(X)$. For a typical pair $(T_1,T_2)\in\cX_1\times\cX_2$ the operators $T_1$ and $T_2$ have no common nontrivial closed invariant subspace. Therefore the closed subalgebra of $\cK(X)$ that is generated by $T_1$ and $T_2$ is $\cK(X)$.
\end{mainthm}

The last theorem concerns operators on $L^p[0,1]$. An operator $T$ on $L^p[0,1]$ is \emph{positive} if $Tf\ge0$ for all $f\ge0$. A \emph{band} is a subspace of the form $L^p(E)=\{f:f=0\text{ a.e.\ outside }E\}$ with a measurable set $E\subseteq[0,1]$; the bands are the closed ideals of this Banach lattice. By a theorem of de Pagter \cite{dP86} every positive compact quasinilpotent operator has a nontrivial invariant band. Let $\Delta=\{(t,r):0\le r\le t\le1\}$, and for $k\in L^2(\Delta)$ let $V_k$ be the Volterra integral operator $(V_kf)(t)=\int_0^tk(t,r)f(r)\,dr$ on $L^2[0,1]$.

\begin{mainthm}\label{thmE}
Let $1<p<\infty$.
\begin{enumerate}[label=(\alph*)]
\item\label{E1} Let $T$ be a typical positive compact quasinilpotent operator on $L^p[0,1]$. Then $\Lat T$ is isomorphic to $[0,1]$, and all closed invariant subspaces of $T$ are bands.
\item\label{E2} Let $T$ be a typical positive compact operator on $L^p[0,1]$. Then $T$ has the properties in Theorem~\textup{\ref{thmB}}, but it has no nontrivial invariant band.
\item\label{E3} For a typical kernel $k\in L^2(\Delta)$ the closed invariant subspaces of $V_k$ on $L^2[0,1]$ are exactly the spaces in~\eqref{eq:volterra}.
\end{enumerate}
\end{mainthm}

Typical means here: typical in the complete metric spaces of all positive operators in $\cQ(L^p[0,1])$, of all positive operators in $\cK(L^p[0,1])$, and in the Hilbert space $L^2(\Delta)$. For positive contractions on Banach spaces with an unconditional basis and the strong operator topology a statement similar to the second half of~\ref{E2} was proved by Gillet \cite{Gil25}. There are many sufficient conditions on the kernel $k$ for the conclusion in~\ref{E3}, for example conditions on the smoothness of $k$ together with $k(t,t)\ne0$; see \cite{GK70,Kal57}. A typical $k\in L^2(\Delta)$ is far from being smooth.

The idea of the proofs is as follows. Suppose that $X$ is reflexive. If $T_j\to T$ in $\cK(X)$ and $x_j\to x$ weakly, then $T_jx_j\to Tx$ in norm. Therefore many statements on the existence of invariant subspaces of $T$ with additional properties define closed sets of compact operators $T$. In this way the property $\Lat T\cong[0,1]$ becomes a $G_\delta$ condition. For spaces that are not reflexive we use elements of the second dual space. For the density we show first that the nilpotent operators of finite rank are dense in $\cQ(X)$. For Hilbert spaces this follows from the triangular form of matrices. In general we use that for a quasinilpotent operator $T$ the operator $T\oplus0\oplus\dots\oplus0$ on a direct sum of many copies of $X$ is close to a nilpotent operator that is given by an explicit matrix with entries in the algebra generated by $T$. The second step is a simple observation: the direct sum of a nilpotent Jordan block and of an operator $0$ on an infinite-dimensional space is close to operators that are similar to small multiples of discrete Volterra operators, and the gaps between the invariant subspaces of these operators are small.

\subsection*{Conventions}
All spaces are complex. For $x\in X$ and $f\in X^*$ let $x\otimes f$ be the operator $z\mapsto f(z)x$. A \emph{projection} is a bounded operator $P$ with $P^2=P$, and an isomorphism of Banach spaces is a bounded bijective linear map. If $\mu\in\C\setminus\{0\}$, $r>0$, and $T\in\cK(X)$ has no eigenvalue of modulus $r$, let $E_{\{\mu\}}(T)$ and $E_r(T)$ be the Riesz projections of $T$ for the sets $\{\mu\}\cap\sigma(T)$ and $\{\lambda\in\sigma(T):|\lambda|>r\}$; they have finite rank, and $E_{\{\mu\}}(T)=0$ if $\mu\notin\sigma(T)$. The rank of $E_{\{\mu\}}(T)$ is the algebraic multiplicity of $\mu$. We write $\ell^p_n$ for $\C^n$ with the norm of $\ell^p$, and $q$ for the number with $\frac1p+\frac1q=1$.

\section{Closed sets of compact operators}\label{sec:closed}

In this section $X$ is a separable Banach space. For $x\in X^{**}$ and $f\in X^*$ we write $\ip xf$ for the value of $x$ at $f$, and we regard $X$ as a subspace of $X^{**}$; so $\ip xf=f(x)$ for $x\in X$. Let $\{h_i:i\ge1\}$ be a dense subset of $X$, and let $\kappa_m\in(0,\frac1{4m}]$, $m\ge1$, be fixed numbers.

For $i,j,m\ge1$ let $\Gamma_{i,j,m}$ be the set of all $T\in\cK(X)$ for which there are $x,y\in X^{**}$ and $f,g\in X^*$ with
\begin{equation}\label{eq:gamma}
\begin{gathered}
\|x-h_i\|\le\kappa_m,\quad\|y-h_j\|\le\kappa_m,\quad\|f\|\le m,\quad\|g\|\le m,\quad|f(h_i)|\ge\tfrac12,\quad|g(h_j)|\ge\tfrac12,\\
\ip y{(T^*)^kf}=0\ \text{ and }\ \ip x{(T^*)^kg}=0\ \text{ for all }k\ge1.
\end{gathered}
\end{equation}
Since $m\kappa_m\le\frac14$, these conditions imply $|\ip xf|\ge\frac14$ and $|\ip yg|\ge\frac14$. If $x,y\in X$, then the second line says that $f(T^ky)=0$ and $g(T^kx)=0$ for all $k\ge1$.

\begin{lemma}\label{lem:closed}
The sets $\Gamma_{i,j,m}$ are closed in $\cK(X)$.
\end{lemma}

\begin{proof}
Let $T_n\in\Gamma_{i,j,m}$ and $T_n\to T$ in $\cK(X)$, and let $x_n,y_n,f_n,g_n$ satisfy~\eqref{eq:gamma} for $T_n$. The closed balls of $X^*$ and $X^{**}$ are compact for the weak* topologies. So there is a subnet for which $x_n,y_n,f_n,g_n$ converge to elements $x,y\in X^{**}$ and $f,g\in X^*$ in these topologies, and the first line of~\eqref{eq:gamma} is true for these elements. Let $k\ge1$. Since $T^k$ is compact and bounded nets in $X^*$ that converge in the weak* topology converge uniformly on compact subsets of $X$, we have $(T^*)^kf_n\to(T^*)^kf$ and hence $(T_n^*)^kf_n\to(T^*)^kf$ in norm. Therefore $\ip{y_n}{(T_n^*)^kf_n}\to\ip y{(T^*)^kf}$, and similarly for $x_n$ and $g_n$. So $T\in\Gamma_{i,j,m}$.
\end{proof}

Let $\cK_{\mathrm c}(X)$ be the set of all $T\in\cK(X)$ such that $\overline{TM}=M$ for all $M\in\Lat T$ and $\Lat T$ is a chain.

\begin{proposition}\label{prop:gdelta}
If $T\in\cK(X)$ does not belong to any of the sets $\Gamma_{i,j,m}$, then $T\in\cK_{\mathrm c}(X)$. If $X$ is reflexive, then the converse is also true, and $\cK_{\mathrm c}(X)$ is a $G_\delta$ subset of $\cK(X)$.
\end{proposition}

\begin{proof}
For $x\in X$ let $[x]$ be the closed linear span of the vectors $T^kx$, $k\ge0$. Suppose first that $\overline{TM}\ne M$ for some $M\in\Lat T$. We choose $x\in M\setminus\overline{TM}$ and $f\in X^*$ with $f(x)=1$ that vanishes on $TM$, and we put $y=x$ and $g=f$. If $\Lat T$ is not a chain, then there are $M,L\in\Lat T$ with $x\in M\setminus L$ and $y\in L\setminus M$, and we choose $f,g\in X^*$ with $f(x)=g(y)=1$ such that $f$ vanishes on $L$ and $g$ vanishes on $M$. In both cases $f(T^ky)=g(T^kx)=0$ for $k\ge1$. Let $m\ge\max(\|f\|,\|g\|)$, and choose $i$ and $j$ with $\|x-h_i\|\le\kappa_m$ and $\|y-h_j\|\le\kappa_m$. Then $|f(h_i)|\ge1-m\kappa_m\ge\frac12$ and $|g(h_j)|\ge\frac12$. So $T\in\Gamma_{i,j,m}$.

Now let $X$ be reflexive and $T\in\Gamma_{i,j,m}$, and let $x,y\in X$ and $f,g\in X^*$ be as in~\eqref{eq:gamma}. Suppose that $T\in\cK_{\mathrm c}(X)$. Since $f$ vanishes on $T[y]$, it vanishes on $\overline{T[y]}=[y]$. But $f(x)\ne0$, so $x\notin[y]$, and in the same way $y\notin[x]$. So $\Lat T$ is not a chain, a contradiction. The last statement follows from Lemma~\ref{lem:closed}.
\end{proof}

\begin{lemma}\label{lem:interval}
Let $X\ne0$, and let $T$ be a compact quasinilpotent operator on $X$. Then $\Lat T$ is isomorphic to $[0,1]$ if and only if $T\in\cK_{\mathrm c}(X)$.
\end{lemma}

\begin{proof}
Let $T\in\cK_{\mathrm c}(X)$. Suppose that there are $L\subsetneq M$ in $\Lat T$ with no element of $\Lat T$ between them. The operator that $T$ induces on $M/L$ is compact and has no nontrivial closed invariant subspace. By \cite{AS54} $\dim(M/L)=1$, and $T$ induces the multiplication by a number $\lambda$ on $M/L$. If $\lambda\ne0$, then the range of $T|_M-\lambda$ is contained in $L$, and $\lambda$ is in the spectrum of the compact operator $T|_M$ and hence an eigenvalue of $T$. This is impossible. So $\lambda=0$ and $TM\subseteq L$, a contradiction. Hence for all $L\subsetneq M$ in $\Lat T$ there is an element of $\Lat T$ strictly between $L$ and $M$. The chain $\Lat T$ is a complete lattice with more than one element. By a theorem of Cantor it is isomorphic to $[0,1]$ if it has a countable subset $\mathcal D$ that is order dense, that is, for all $L\subsetneq M$ in $\Lat T$ there is $N\in\mathcal D$ with $L\subsetneq N\subsetneq M$. Let $\{x_k:k\ge1\}$ be a dense subset of the unit ball of $X$. The function $\varphi(M)=\sum_k2^{-k}\operatorname{dist}(x_k,M)$ is strictly decreasing on $\Lat T$. Let $\mathcal D$ be a countable subset of $\Lat T$ such that $\varphi(\mathcal D)$ is dense in $\varphi(\Lat T)$. If $L\subsetneq M$, then there is $N'\in\Lat T$ with $\varphi(M)<\varphi(N')<\varphi(L)$, and hence also $N\in\mathcal D$ with $\varphi(M)<\varphi(N)<\varphi(L)$. So $\mathcal D$ is order dense.

Conversely, let $\Lat T\cong[0,1]$. If $M\in\Lat T$ and $L=\overline{TM}\ne M$, then all closed subspaces between $L$ and $M$ are invariant. Since they form a chain, $\dim(M/L)=1$, and there is no element of $\Lat T$ between $L$ and $M$. This is impossible in $[0,1]$. So $T\in\cK_{\mathrm c}(X)$.
\end{proof}

\section{Matrices and nilpotent operators}\label{sec:nilp}

\begin{lemma}\label{lem:klambda}
Let $X$ be a Banach space. For every $\Lambda$ as in Section~\ref{sec:intro} the set $\cK_\Lambda(X)$ is closed in $\cK(X)$. In particular $\cQ(X)$ is closed.
\end{lemma}

\begin{proof}
Let $T_j\in\cK_\Lambda(X)$ and $T_j\to T$ in $\cK(X)$, and let $\mu\ne0$. Choose a closed disc $D$ with centre $\mu$ that does not contain $0$, any eigenvalue of $T$ different from $\mu$ or any $\lambda_n\ne\mu$. For large $j$ the Riesz projections of $T_j$ for the interior of $D$ exist, and they converge to $E_{\{\mu\}}(T)$ in norm. So their ranks agree for large $j$. This means that $\mu$ is an eigenvalue of $T$ if and only if $\mu=\lambda_n$ for some $n$, and that its algebraic multiplicity is $m_n$ in this case.
\end{proof}

\subsection{Systems}
Let $X$ be one of the spaces $\ell^p$ and $L^p[0,1]$ with $1\le p<\infty$, or $c_0$. In the case of $c_0$ let $p=\infty$, so that $\ell^p_n$ is $\C^n$ with the maximum norm. A \emph{system} in $X$ is a finite sequence $u=(u_1,\dots,u_n)$ of the following kind. If $X=\ell^p$ or $X=c_0$, then the $u_i$ are pairwise different vectors of the standard basis, and $u_i'\in X^*$ are the corresponding coordinate functionals. If $X=L^p[0,1]$, then $u_i=|A_i|^{-1/p}1_{A_i}$ with pairwise disjoint measurable sets $A_i$ of positive measure, and $u_i'(f)=|A_i|^{-1/q}\int_{A_i}f$. Here $|A|$ is the Lebesgue measure of $A$. In all cases $u_i'(u_j)=\delta_{ij}$, the map $(c_i)\mapsto\sum_ic_iu_i$ is an isometry of $\ell^p_n$ into $X$, and the map $x\mapsto(u_i'(x))$ from $X$ to $\ell^p_n$ has norm $1$. So $P_u=\sum_iu_i\otimes u_i'$ is a projection of norm $1$, and for every matrix $J=(\tau_{ij})\in\C^{n\times n}$ the operator
\[
J_u=\sum_{i,j}\tau_{ij}\,u_i\otimes u_j'
\]
has the norm of $J$ as an operator on $\ell^p_n$. If $1<p\le\infty$, then there are systems $u$ for which $P_u$ and $P_u^*$ are arbitrarily close to the identity on given finite subsets of $X$ and $X^*$, and for $X=L^p[0,1]$ we can suppose that the union of the sets $A_i$ does not have full measure. Such systems can be extended to longer ones. If $T\in\cK(X)$, we can therefore choose $u$ such that $\|T-P_uTP_u\|$ is arbitrarily small, since the images of the unit balls under $T$ and $T^*$ are relatively compact.

\subsection{A nilpotent matrix}
For $l\ge0$ let $h_l(z_1,\dots,z_r)$ be the complete homogeneous symmetric polynomial of degree $l$, that is, the sum of all monomials of degree $l$ in $z_1,\dots,z_r$. So
\begin{equation}\label{eq:hl}
\prod_{i=1}^r(1-z_ix)^{-1}=\sum_{l\ge0}h_l(z_1,\dots,z_r)x^l .
\end{equation}

\begin{lemma}\label{lem:numbers}
Let $K\ge1$ and $0<d\le\frac12$. There are $M>K$ and $z_1,\dots,z_M\in\C$ with $z_1=1$ and $|z_i|\le d$ for $i\ge2$ such that
\[
h_l(z_1,\dots,z_{M-l+1})=0\ \ (1\le l\le K),\qquad|h_l(z_1,\dots,z_r)|\le2\cdot5^l\ \ (l>K,\ 1\le r\le M).
\]
\end{lemma}

\begin{proof}
Let $n>Kd^{-K}$ be an integer, and let $\gamma(x)=1+\sum_{k=1}^Kc_kx^k$ be the Taylor polynomial of degree $K$ of $(1-x)^{-1/n}$. Then $\gamma(x)^n=(1-x)^{-1}+O(x^{K+1})$, that is,
\begin{equation}\label{eq:gn}
(1-x)\,\gamma(x)^n=1+O(x^{K+1}) .
\end{equation}
We have $c_k=\frac1n\prod_{j=1}^{k-1}\frac{1/n+j}{j+1}\in(0,\frac1n]$. So $|\gamma(x)-1|\le\frac Knd^{-K}<1$ for $|x|\le\frac1d$, and hence $\gamma(x)=\prod_{j=1}^K(1-\zeta_jx)$ with $|\zeta_j|<d$. Let $M=1+nK$, let $z_1=1$, and let $z_2,\dots,z_M$ be the sequence $\zeta_1,\dots,\zeta_K$, repeated $n$ times. By~\eqref{eq:gn} $\prod_{i\le M}(1-z_ix)^{-1}=1+O(x^{K+1})$. Let $1\le l\le K$. We multiply this series by the product of the $l-1$ factors $1-z_ix$ with $M-l+1<i\le M$, which is a polynomial of degree at most $l-1$, and see from~\eqref{eq:hl} that $h_l(z_1,\dots,z_{M-l+1})$, the coefficient of $x^l$, is $0$.

Let $1\le r\le M$ and $|x|=\frac14$. The product $\prod_{i\le r}(1-z_ix)$ consists of the factor $1-x$, of $\gamma(x)^m$ with some $m\le n$, and of fewer than $K$ further factors $1-\zeta_jx$. Since $|\gamma(x)-1|\le\frac1n\sum_{k\ge1}4^{-k}=\frac1{3n}$, we have $|\gamma(x)|^m\ge(1-\frac1{3n})^n\ge\frac23$. So the modulus of the product is at least $\frac34\cdot\frac23\cdot(\frac78)^K$. By Cauchy's estimates $|h_l(z_1,\dots,z_r)|\le4^l\cdot2\cdot(\frac87)^K\le2\cdot5^l$ for $l>K$.
\end{proof}

\begin{lemma}\label{lem:nilmatrix}
Let $Y$ be a Banach space, let $a\in\cB(Y)$, let $z_1,\dots,z_M\in\C$ and $t>0$. Let $E_{ij}$ be the matrix units, and let $\mathsf N_a$ be the operator
\[
\mathsf N_a=\sum_{i=1}^Mz_ia\otimes E_{ii}+t\sum_{i=1}^{M-1}1\otimes E_{i+1,i}-\sum_{l=1}^Mt^{1-l}h_l(z_1,\dots,z_{M-l+1})\,a^l\otimes E_{M-l+1,M}
\]
on $Y^M$. Then $\mathsf N_a^M=0$.
\end{lemma}

\begin{proof}
Let $\mathcal A$ be the commutative algebra $\C[a]$. The polynomials $p_i=t^{1-i}\prod_{s<i}(x-z_sa)$, $1\le i\le M$, form a basis of the $\mathcal A$-module $\mathcal A[x]/(x^M)$. We show that $\mathsf N_a$ is the matrix of the multiplication by $x$ with respect to this basis; then $\mathsf N_a^M=0$. For $i<M$ we have $xp_i=z_ia\,p_i+t\,p_{i+1}$. For $i=M$ we have $xp_M=z_Ma\,p_M+t^{1-M}\prod_{s\le M}(x-z_sa)$. By Newton's interpolation formula for the polynomial $x^M$ and the points $z_1a,\dots,z_Ma$
\[
x^M=\prod_{s\le M}(x-z_sa)+\sum_{i=1}^Mh_{M-i+1}(z_1a,\dots,z_ia)\prod_{s<i}(x-z_sa) .
\]
So modulo $x^M$ the product $t^{1-M}\prod_{s\le M}(x-z_sa)$ is $-\sum_it^{i-M}h_{M-i+1}(z_1,\dots,z_i)\,a^{M-i+1}p_i$. With $l=M-i+1$ this is the last column in the definition of $\mathsf N_a$.
\end{proof}

\subsection{Approximation by nilpotent matrices}

\begin{proposition}\label{prop:approx}
Let $X$ be one of the spaces $\ell^p$ and $L^p[0,1]$ with $1<p<\infty$, or $c_0$. Let $T\in\cK(X)$, $0<t\le\frac12$ and $0<\rho<\frac t{10}$ such that $T$ has no eigenvalue of modulus $\rho$. Let $F\subset X$ be finite and $\eta>0$. There are a system $u$ and a matrix $J$ with $\|T-J_u\|<4t$ and $\|P_ux-x\|<\eta$ for $x\in F$ such that the nonzero eigenvalues of $J$ are the eigenvalues $\mu$ of $T$ with $|\mu|>\rho$, with the same algebraic multiplicities. For $X=L^p[0,1]$ the union of the sets that belong to $u$ does not have full measure.
\end{proposition}

\begin{proof}
Let $G=\ran E_\rho(T)$. We consider systems $v=(v_1,\dots,v_s)$ for which $T_0=P_vTP_v$ is close to $T$ in norm. Then $T_0$ has no eigenvalue of modulus $\rho$, and $E_\rho(T_0)$ is close to $E_\rho(T)$. So $E_\rho(T)$ maps $\ran E_\rho(T_0)$ isomorphically onto $G$. Let $Z$ be this isomorphism. For $x\in\ran E_\rho(T_0)$ we have $ZT_0x-TZx=E_\rho(T)(T_0-T)x$. So the operator $b=Z^{-1}T|_GZE_\rho(T_0)$ is close to $T_0E_\rho(T_0)$. Hence we can choose $v$ such that
\[
\|T-T_0\|<t,\qquad\|b-T_0E_\rho(T_0)\|<\tfrac t2,\qquad\|P_vx-x\|<\tfrac\eta2\ \ (x\in F).
\]
Let $Y=P_vX$ and $E=E_\rho(T_0)|_Y$. We regard $T_0$ and $b$ as operators on $Y$. The nonzero eigenvalues of $b$ are the eigenvalues of $T$ of modulus greater than $\rho$, with the same multiplicities, and $bE=Eb=b$. The operator $a=T_0(1-E)$ on $Y$ has a spectral radius less than $\rho<\frac t{10}$. So there is $K\ge2$ with $\|a^l\|\le(\frac t{10})^l$ for all $l>K$. Choose $d\in(0,\frac12]$ with $d\|a\|\le\frac t2$, let $z_1,\dots,z_M$ be as in Lemma~\ref{lem:numbers}, and let $\mathsf N_a$ be the operator in Lemma~\ref{lem:nilmatrix} on $Y^M$ with the norm of the $\ell^p$-sum. Then
\begin{equation}\label{eq:Na}
\|\mathsf N_a-a\otimes E_{11}\|\le d\|a\|+t+\sum_{l>K}t^{1-l}\cdot2\cdot5^l\Bigl(\frac t{10}\Bigr)^l\le\frac t2+t+2t\,2^{-K}\le2t .
\end{equation}
Let $\mathsf T=b\otimes E_{11}+\mathsf N_a$. Since $T_0=T_0E+a$, we have $\|\mathsf T-T_0\otimes E_{11}\|<\frac t2+2t<3t$. We have $aE=Ea=0$. So $\mathsf E=E\otimes1$ commutes with $\mathsf N_a$ and with $\mathsf T$. On $\ker\mathsf E$ the operator $\mathsf T$ agrees with $\mathsf N_a$ and is nilpotent. On $\ran\mathsf E$ it is $b\otimes E_{11}+t\sum_i1\otimes E_{i+1,i}$, a block triangular matrix whose diagonal blocks are the restriction of $b$ to $\ran E$ and $0$. So the nonzero eigenvalues of $\mathsf T$ are those of $b$, with the same multiplicities. Finally we extend $v$ to a system $u$ with $sM$ elements, for $X=L^p[0,1]$ such that the union of the sets still does not have full measure, and identify $Y^M$ with $P_uX$ such that the first copy of $Y$ is $P_vX=Y$. Then $T_0\otimes E_{11}$ becomes $T_0$, $\mathsf T$ becomes $J_u$ for a matrix $J$, and $\|T-J_u\|<t+3t$. For $x\in F$ we have $P_ux-x=(P_u-1)(x-P_vx)$, and the norm of this vector is less than $\eta$.
\end{proof}

\begin{corollary}\label{cor:nilp}
Let $X$ be as in Proposition~\textup{\ref{prop:approx}}. The operators $J_u$ with a system $u$ in $X$ of some length $n$ and a matrix $J$ with $J^n=0\ne J^{n-1}$ are dense in $\cQ(X)$.
\end{corollary}

\begin{proof}
If $T\in\cQ(X)$, then the matrix $J$ in Proposition~\ref{prop:approx} is nilpotent, and $t$ is arbitrarily small. The nilpotent matrices with only one Jordan block are dense in the set of all nilpotent $n\times n$ matrices, as one sees from the Jordan form.
\end{proof}

For $p=2$ there is a simpler proof of the density of the nilpotent operators of finite rank. In this case we can choose an orthonormal basis of $P_vX$ for which the matrix of $T_0$ is triangular, and replace its diagonal entries by $0$.

For $L^1[0,1]$ and $\ell^1$ we need other projections, because finite subsets of $L^\infty[0,1]$ and of $\ell^\infty$ cannot be approximated as above.

\begin{lemma}\label{lem:nilp1}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item\label{n1a} The operators $J_u$ with a system $u$ in $L^1[0,1]$ for which the union of the sets $A_i$ is $[0,1]$ and a nilpotent matrix $J$ are dense in $\cQ(L^1[0,1])$.
\item\label{n1b} The operators $D^{-1}J_uD$ are dense in $\cQ(\ell^1)$, where $u$ is a system in $\ell^1$, $J$ is a nilpotent matrix, and $D$ is an invertible operator on $\ell^1$ with $\|D\|,\|D^{-1}\|\le2$ such that $Dx$ has only finitely many nonzero coordinates if this is true for $x$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $T\in\cQ(X)$ and $0<t\le\frac12$. In both cases we choose a projection $P$ of finite rank and norm $1$ such that $T_0=PTP$ satisfies $\|T-T_0\|<t$ and has a spectral radius less than $\frac t{10}$, which is possible by the continuity of the spectral radius on $\cK(X)$. Let $Y=PX$, let $a$ be the restriction of $T_0$ to $Y$, and let $\mathsf N_a$ be the operator on the $\ell^1$-sum $Y^M$ for which~\eqref{eq:Na} holds, as in the proof of Proposition~\ref{prop:approx}. We define operators $\iota:Y^M\to X$ and $\pi:X\to Y^M$ with $\|\iota\|,\|\pi\|\le2$, $\pi\iota=1$ and $\iota(a\otimes E_{11})\pi=T_0$. Then $N=\iota\mathsf N_a\pi$ is nilpotent, and $\|N-T_0\|\le8t$. So $\|N-T\|<9t$.

(a) Let $X=L^1[0,1]$. For a suitable partition of $[0,1]$ into sets $A_1,\dots,A_s$ of positive measure the conditional expectation $P$, that is, $Pf=\sum_k|A_k|^{-1}\bigl(\int_{A_k}f\bigr)1_{A_k}$, has the required properties, because the images of the unit balls under $T$ and $T^*$ are relatively compact, and finitely many functions in $L^1$ or $L^\infty$ are close in norm to functions that are constant on the sets of such a partition. We identify $A_k$ with $A_k\times[0,1]$, with the product measure. Let $\varrho_1=\sigma_1=1$ on $[0,1]$. Let $B_2,\dots,B_M$ be disjoint subsets of $[0,1]$ of positive measure, and for $i\ge2$ let $\sigma_i$ be $1$ on one half of $B_i$, $-1$ on the other half and $0$ elsewhere, and $\varrho_i=|B_i|^{-1}\sigma_i$. So $\int\sigma_i\varrho_j=\delta_{ij}$. Let
\[
\iota(y_1,\dots,y_M)=\sum_iy_i\otimes\varrho_i,\qquad\pi f=\bigl(P((1\otimes\sigma_i)f)\bigr)_{i\le M} .
\]
We have $\|\iota\|\le1$, since $\int|\varrho_i|=1$, and $\|\pi\|\le2$, since $\sum_i|\sigma_i|\le2$. The other properties are clear. All functions in the range of $N$ are constant on the sets of a finite partition of $[0,1]$, and $Nf$ depends only on the integrals of $f$ over these sets. So $N=J_u$ for the system $u$ that belongs to this partition and a nilpotent matrix $J$.

(b) Let $X=\ell^1$, and let $(\delta_j)$ be the standard basis and $(\delta_j')$ the coordinate functionals. For a suitable partition of $\N$ into sets $A_1,\dots,A_s$ and $j_k\in A_k$ the projection $P=\sum_k\delta_{j_k}\otimes1_{A_k}$ has the required properties; here $1_{A_k}\in\ell^\infty$ is regarded as a functional, and we use partitions on whose sets given finitely many elements of $\ell^\infty$ are almost constant and that contain the sets $\{1\},\dots,\{j_0\}$ for a large $j_0$. One of the sets, say $A_r$, is infinite. We choose pairwise different numbers $j(i,k)\in A_r\setminus\{j_r\}$ for $2\le i\le M$ and $1\le k\le s$. For $y_i=\sum_ky_{ik}\delta_{j_k}$ and $x\in\ell^1$ let
\[
\iota(y_1,\dots,y_M)=y_1+\sum_{i\ge2}\sum_ky_{ik}(\delta_{j(i,k)}-\delta_{j_r}),\qquad\pi x=\Bigl(Px,\bigl(\textstyle\sum_kx_{j(i,k)}\delta_{j_k}\bigr)_{i\ge2}\Bigr).
\]
Then $\|\iota\|,\|\pi\|\le2$, $\pi\iota=1$, and $\iota(a\otimes E_{11})\pi=aP=T_0$. Let $D=1+\sum_k\delta_{j_k}\otimes(1_{A_k}-\delta_{j_k}')$. So $D\delta_{j_k}=\delta_{j_k}$, and $D\delta_j=\delta_j+\delta_{j_k}$ for $j\in A_k\setminus\{j_k\}$. Hence $D$ is invertible, $D^{-1}=1-\sum_k\delta_{j_k}\otimes(1_{A_k}-\delta_{j_k}')$, and both norms are at most $2$. We have $D(\delta_{j(i,k)}-\delta_{j_r})=\delta_{j(i,k)}$, $1_{A_k}\circ D^{-1}=\delta_{j_k}'$ and $\delta_{j(i,k)}'\circ D^{-1}=\delta_{j(i,k)}'$. So $DND^{-1}=J_u$ for the system $u$ of all vectors $\delta_{j_k}$ and $\delta_{j(i,k)}$ and a nilpotent matrix $J$.
\end{proof}

\section{Quasinilpotent operators}\label{sec:quasi}

In this section we prove Theorem~\ref{thmA}. Let $X$ be one of the spaces $\ell^p$ and $L^p[0,1]$ with $1\le p<\infty$, or $c_0$, and $p=\infty$ in the last case.

\subsection{A discrete Volterra operator}
Let $l\ge2$, let $\delta_1,\dots,\delta_l$ be the standard basis of $\ell^p_l$ and $\delta_1',\dots,\delta_l'$ the coordinate functionals. We define vectors $e\in\ell^p_l$ and functionals $e'$ by
\[
e=l^{-1/p}\sum_b\delta_b,\quad e'=l^{-1/q}\sum_b\delta_b'\quad(p<\infty),\qquad e=\tfrac1l\sum_bb\,\delta_b,\quad e'=\tfrac2{l+1}\sum_b\delta_b'\quad(p=\infty).
\]
In both cases $e'(e)=1$. Let $V_{(l)}$ be the operator on $\ell^p_l$ whose matrix has the entries $e_be'_{b'}$ for $b'<b$ and $0$ for $b'\ge b$. Its norm is at most $2$. Let $J$ be an $n\times n$ matrix with $J^n=0\ne J^{n-1}$, and let $S$ be the $n\times n$ matrix with the entries $1$ below the diagonal and $0$ elsewhere. For every $c>0$ there is an invertible matrix $R$ with $R^{-1}(cS)R=J$. Hence
\begin{equation}\label{eq:disc}
A:=cV_{(l)}\otimes1+(e\otimes e')\otimes J=(1\otimes R)^{-1}\,cU\,(1\otimes R),\qquad U=V_{(l)}\otimes1+(e\otimes e')\otimes S ,
\end{equation}
as operators on $\ell^p_l\otimes\C^n$ with the norm of $\ell^p$. We write the elements of this space as $h=\sum_b\delta_b\otimes h(b)$ with $h(b)\in\ell^p_n$. If $p<\infty$, let $\omega(h)=\max_b\|h(b)\|$. If $p=\infty$ and $h=e\otimes\gamma$ with $\gamma\in\ell^p_n$, let $\omega(h)=\frac1l\|\gamma\|$.

\begin{lemma}\label{lem:discrete}
Let $x,y\in\ell^p_l\otimes\C^n$, and let $f$ and $g$ be functionals on this space with $f(A^ky)=0$ and $g(A^kx)=0$ for all $k\ge1$. Then for all $h$ and $h'$ for which $\omega(h)$ and $\omega(h')$ are defined
\[
|f(h)|\le\|f\|\bigl(\|h-x\|+\omega(h)\bigr)\qquad\text{or}\qquad|g(h')|\le\|g\|\bigl(\|h'-y\|+\omega(h')\bigr).
\]
\end{lemma}

\begin{proof}
Let $\epsilon_1,\dots,\epsilon_n$ be the standard basis of $\C^n$. We order the pairs $(a,b)$, $1\le a\le n$, $1\le b\le l$, lexicographically, and we call the coordinate that belongs to $\delta_b\otimes\epsilon_a$ the coordinate with the index $(a,b)$. The entry of the matrix of $U$ in the row $(a,b)$ and the column $(a',b')$ is $e_be'_{b'}\ne0$ if $(a',b')<(a,b)$, and $0$ otherwise. So if $r$ is the smallest index of a nonzero coordinate of a vector $v$, then the vectors $U^kv$, $k\ge1$, span the space of all vectors whose coordinates with an index $\le r$ are $0$.

Let $x'=(1\otimes R)x$, $y'=(1\otimes R)y$, $f'=f\circ(1\otimes R)^{-1}$ and $g'=g\circ(1\otimes R)^{-1}$. Let $r_x$ and $r_y$ be the smallest indices of nonzero coordinates of $x'$ and $y'$, where we take the last index $(n,l)$ if the vector is $0$. Since $g'(U^kx')=0$ for all $k\ge1$, the coordinates of $g'$ with an index greater than $r_x$ are $0$, and the same is true for $f'$ and $r_y$. By symmetry we may assume that $r_x\le r_y=(a,b)$. So the coordinates of $g'$ with an index greater than $(a,b)$ and those of $y'$ with an index less than $(a,b)$ are $0$. For functionals $f$ and $b_1\le l$ let $f(b_1)$ be the functional $z\mapsto f(\delta_{b_1}\otimes z)$ on $\ell^p_n$. Then $g(b_1)(y(b_2))=g'(b_1)(y'(b_2))$ for all $b_1,b_2$, and this number is $0$ if $b_1=b_2\ne b$ and if $b_1=b$, $b_2=b-1$. Hence
\[
g(h')=\sum_{b_1\ne b}g(b_1)\bigl(h'(b_1)-y(b_1)\bigr)+g(b)\bigl(h'(b)\bigr) .
\]
If $p<\infty$, then the second inequality follows from H\"older's inequality. Now let $p=\infty$ and $h'=e\otimes\gamma$. So $\|g\|$ is the sum of the norms of the $g(b_1)$, and $h'(b_1)=\frac{b_1}l\gamma$. If $b=1$, then $\|h'(b)\|=\frac1l\|\gamma\|=\omega(h')$. If $b\ge2$, then
\[
g(b)\bigl(h'(b)\bigr)=g(b)\bigl(h'(b)-h'(b-1)\bigr)+g(b)\bigl(h'(b-1)-y(b-1)\bigr) ,
\]
and the modulus of this number is at most $\|g(b)\|(\omega(h')+\|h'-y\|)$. In both cases the second inequality follows.
\end{proof}

\subsection{Proof of Theorem~\ref{thmA}}

\begin{proposition}\label{prop:density}
Let the numbers $\kappa_m$ and the dense set $\{h_i\}$ in Section~\textup{\ref{sec:closed}} be suitably chosen. Then the sets $\cQ(X)\setminus\Gamma_{i,j,m}$ are dense in $\cQ(X)$ for all $i,j,m\ge1$.
\end{proposition}

\begin{proof}[Proof for $X=L^p\lbrack0,1\rbrack$]
Let $1\le p<\infty$. We take $\kappa_m=\frac1{4m}$ and an arbitrary dense set $\{h_i\}$. By Corollary~\ref{cor:nilp} and Lemma~\ref{lem:nilp1}\ref{n1a} it is sufficient to approximate an operator $J_u$ with a system $u=(u_1,\dots,u_n)$ and a nilpotent matrix $J$. If the union of the corresponding sets $A_1,\dots,A_n$ does not have full measure, we add its complement and a row and a column of zeros to $J$. So we may assume that these sets form a partition of $[0,1]$. After a small change we have $J^n=0\ne J^{n-1}$. For $l\ge2$ we divide each $A_a$ into $l$ sets $A_{a,1},\dots,A_{a,l}$ of the same measure, and we let $P_l$ be the conditional expectation that belongs to the partition of $[0,1]$ into all these sets. We can choose the sets such that $P_lh\to h$ as $l\to\infty$ for all $h\in X$. We identify $P_lX$ with $\ell^p_l\otimes\C^n$ such that $\delta_b\otimes\epsilon_a$ corresponds to $|A_{a,b}|^{-1/p}1_{A_{a,b}}$. Then $u_a=e\otimes\epsilon_a$ and $J_u=\bigl((e\otimes e')\otimes J\bigr)P_l$. Let $c>0$ and $T_l=AP_l$ with $A$ as in~\eqref{eq:disc}. Then $T_l\in\cQ(X)$ by~\eqref{eq:disc}, since $U$ is strictly triangular, and $\|T_l-J_u\|\le2c$. We show that for fixed $i,j,m$ and $c$ we have $T_l\notin\Gamma_{i,j,m}$ if $l$ is sufficiently large. Since $c$ is arbitrarily small, this proves the proposition.

Suppose that $T_l\in\Gamma_{i,j,m}$, and let $x,y,f,g$ be as in~\eqref{eq:gamma} for $T_l$. Since $T_l=P_lT_lP_l$, the equations in~\eqref{eq:gamma} remain true if we replace $x$ and $y$ by $P_l^{**}x$ and $P_l^{**}y$ and $f$ and $g$ by $f\circ P_l$ and $g\circ P_l$. The vectors $P_l^{**}x$ and $P_l^{**}y$ belong to $P_lX$. We apply Lemma~\ref{lem:discrete} to $h=P_lh_i$ and $h'=P_lh_j$. Since $\|h-P_l^{**}x\|\le\kappa_m$ and $f(P_lh)=f(h)$, we get
\[
|f(h_i)|\le|f(h)|+m\|h_i-h\|\le m\bigl(\kappa_m+\omega(P_lh_i)+\|h_i-P_lh_i\|\bigr)
\]
or the corresponding inequality for $g$, $h_j$. The set $D_b=\bigcup_aA_{a,b}$ has the measure $\frac1l$, and $\omega(P_lh_i)=\max_b\|1_{D_b}P_lh_i\|\le\max_b\|1_{D_b}h_i\|$. This tends to $0$ as $l\to\infty$, since $|h_i|^p$ is integrable. As $m\kappa_m=\frac14$, the right side is less than $\frac12$ for large $l$. This contradicts~\eqref{eq:gamma}.
\end{proof}

\begin{proof}[Proof for $X=\ell^p$ and $X=c_0$]
On $\ell^p_l$ we define a linear map $B$ as follows. Let $z=\delta_1+e$. For $x=\sum_bx_b\delta_b$ let $x^0=x-x_1\delta_1$ and
\[
Bx=x_1e+x^0-\frac{e'(x^0)}{e'(z)}\,z .
\]
Then $B\delta_1=e$ and $e'\circ B=\delta_1'$. We have $\|e\|\le1$, $\|e'\|\le2$ and $\|z\|\le2$, and both $e'(z)$ and the first coordinate $z_1$ of $z$ are at least $1$. So $\|B\|\le6$. If $v=Bx$, then $x_1=e'(v)$, and $w=v-x_1e$ is equal to $x^0-\lambda z$ with a number $\lambda$. Since the first coordinate of $x^0$ is $0$, $\lambda=-w_1/z_1$. Hence $B$ is invertible, and from $\|w\|\le3\|v\|$ and $\|x^0\|\le3\|w\|$ we get $\|B^{-1}\|\le11$. Let $C=11$. We choose $\kappa_m=\frac1{16C^2m}$ and a dense set $\{h_i\}$ such that every $h_i$ has only finitely many nonzero coordinates.

We fix $i$, $j$ and $m$. By Corollary~\ref{cor:nilp} and Lemma~\ref{lem:nilp1}\ref{n1b} it is sufficient to approximate an operator $D^{-1}J_uD$ with a system $u$, a nilpotent matrix $J$ and an operator $D$ as in Lemma~\ref{lem:nilp1}\ref{n1b}, where $D=1$ if $X\ne\ell^1$. We extend $u$ and add zeros to $J$ such that $Dh_i$ and $Dh_j$ belong to the span of $u=(u_1,\dots,u_n)$, and after a small change we have $J^n=0\ne J^{n-1}$. Let $Dh_i=\sum_a\gamma_au_a$ and $Dh_j=\sum_a\gamma_a'u_a$. For $l\ge2$ we choose a system of length $ln$ that contains $u$, and we identify its linear span $X_l$ with $\ell^p_l\otimes\C^n$ such that $u_a$ corresponds to $\delta_1\otimes\epsilon_a$. Let $c>0$, and let $T_l$ be $0$ on the other basis vectors of $X$ and
\[
T_l=(B\otimes1)^{-1}A(B\otimes1)=c\,(B^{-1}V_{(l)}B)\otimes1+(\delta_1\otimes\delta_1')\otimes J
\]
on $X_l$, with $A$ as in~\eqref{eq:disc}. Then $T_l$ is nilpotent, and $\|T_l-J_u\|\le2cC^2$. We show that for fixed $i,j,m$ and $c$ we have $D^{-1}T_lD\notin\Gamma_{i,j,m}$ if $l$ is sufficiently large. Since $c$ is arbitrarily small, this proves the proposition.

Suppose that $D^{-1}T_lD\in\Gamma_{i,j,m}$, and let $x,y,f,g$ be as in~\eqref{eq:gamma} for this operator. Let $\Pi$ be the coordinate projection onto $X_l$. So $T_l=\Pi T_l\Pi$, and $\Pi^{**}$ maps $X^{**}$ into $X_l$. Let
\begin{gather*}
\hat x=(B\otimes1)\Pi^{**}D^{**}x,\qquad\hat y=(B\otimes1)\Pi^{**}D^{**}y,\\
\hat f=f\circ D^{-1}|_{X_l}\circ(B\otimes1)^{-1},\qquad\hat g=g\circ D^{-1}|_{X_l}\circ(B\otimes1)^{-1} .
\end{gather*}
For $k\ge1$ we have $\hat f(A^k\hat y)=f(D^{-1}T_l^k\Pi^{**}D^{**}y)=\ip y{((D^{-1}T_lD)^*)^kf}=0$, and similarly $\hat g(A^k\hat x)=0$. We apply Lemma~\ref{lem:discrete} to $\hat x,\hat y,\hat f,\hat g$ and to $h=(B\otimes1)Dh_i=e\otimes\gamma$ and $h'=(B\otimes1)Dh_j=e\otimes\gamma'$ with $\gamma=(\gamma_a)$ and $\gamma'=(\gamma'_a)$. We have $\hat f(h)=f(h_i)$, $\|\hat f\|\le2Cm$, $\|h-\hat x\|\le2C\kappa_m$, and $\omega(h)$ is $l^{-1/p}\|\gamma\|$ or, for $X=c_0$, $\frac1l\|\gamma\|$. So
\[
|f(h_i)|\le2Cm\bigl(2C\kappa_m+\omega(h)\bigr)\qquad\text{or}\qquad|g(h_j)|\le2Cm\bigl(2C\kappa_m+\omega(h')\bigr) .
\]
Since $4C^2m\kappa_m=\frac14$ and $\omega(h),\omega(h')\to0$ as $l\to\infty$, this contradicts~\eqref{eq:gamma} for large $l$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thmA}]
By Lemma~\ref{lem:closed}, Proposition~\ref{prop:density} and Baire's theorem the set of all $T\in\cQ(X)$ that do not belong to any of the sets $\Gamma_{i,j,m}$ is a dense $G_\delta$ subset of $\cQ(X)$. By Proposition~\ref{prop:gdelta} and Lemma~\ref{lem:interval} it is contained in the set of all $T\in\cQ(X)$ with $\Lat T\cong[0,1]$, and if $X$ is reflexive, then the two sets are equal.
\end{proof}

\subsection{Operators that are similar to the Volterra operator}
Let $1\le p<\infty$ and $n\ge1$. Let $I=[0,\frac1n]$ and $I_i=[\frac{i-1}n,\frac in]$, $1\le i\le n$. We identify $f\in L^p[0,1]$ with $(f_1,\dots,f_n)\in L^p(I)\otimes\C^n$, where $f_i(t)=f(t+\frac{i-1}n)$. Let $V_I$ be the operator $(V_If)(t)=\int_0^tf(r)\,dr$ on $L^p(I)$, and let $w=n^{1/p}1_I$ and $w'(f)=n^{1/q}\int_If$. Then
\[
(Vf)_i=V_If_i+\sum_{j<i}\Bigl(\int_If_j\Bigr)1_I ,\qquad\text{that is,}\qquad V=V_I\otimes1+\tfrac1n(w\otimes w')\otimes S
\]
with the matrix $S$ from above. If $J$ is an $n\times n$ matrix with $J^n=0\ne J^{n-1}$, then for every $c>0$ there is an invertible matrix $R_c$ with $R_c^{-1}(\frac cnS)R_c=J$. Hence
\begin{equation}\label{eq:Ac}
(1\otimes R_c)^{-1}\,cV\,(1\otimes R_c)=cV_I\otimes1+(w\otimes w')\otimes J .
\end{equation}
We have $\|V_I\|\le\frac1n$. The operator $(w\otimes w')\otimes J$ is $J_u$ for the system $u_i=n^{1/p}1_{I_i}$, $1\le i\le n$.

\begin{proposition}\label{prop:dense}
Let $1\le p<\infty$. The operators on $L^p[0,1]$ that are similar to $V$ are dense in $\cQ(L^p[0,1])$.
\end{proposition}

\begin{proof}
By Corollary~\ref{cor:nilp} and Lemma~\ref{lem:nilp1}\ref{n1a} it is sufficient to approximate $J_u$, where $u$ is a system for which the sets $A_1,\dots,A_s$ form a partition of $[0,1]$ and $J$ is a nilpotent matrix. For $n\ge s$ we divide $A_s$ into $n-s+1$ sets of positive measure. All functions in the range of $J_u$ are constant on the sets of the new partition, and $J_uf$ depends only on the integrals of $f$ over these sets. So $J_u=J'_v$ for the system $v=(v_1,\dots,v_n)$ that belongs to this partition and a nilpotent matrix $J'$. There is a matrix $J''$ with $\|J''-J'\|<\frac1n$ and $J''^n=0\ne J''^{n-1}$. Let $D_1,\dots,D_n$ be the sets of the new partition. For every $i$ there is an isometric isomorphism of $L^p(D_i)$ onto $L^p(I_i)$ that maps $v_i$ to $n^{1/p}1_{I_i}$ and transforms the functional $v_i'$ into the integral with the factor $n^{1/q}$; it is given by a bijection that multiplies the measure by a constant. The direct sum of these isomorphisms transforms $J''_v$ into $(w\otimes w')\otimes J''$, and by~\eqref{eq:Ac} with $c=1$ the distance of this operator from an operator that is similar to $V$ is at most $\frac1n$. So the distance of $J_u$ from the operators that are similar to $V$ is at most $\frac2n$.
\end{proof}

For $p=2$ this proposition is a theorem of Herrero \cite{Her78b}.

\begin{corollary}\label{cor:larson}
Let $\HH$ be a separable infinite-dimensional Hilbert space. A typical $T\in\cQ(\HH)$ is similar to an operator on $L^2[0,1]$ whose closed invariant subspaces are exactly the spaces in~\eqref{eq:volterra}.
\end{corollary}

\begin{proof}
Let $\Lat T\cong[0,1]$. Then $\Lat T$ and the set of the spaces in~\eqref{eq:volterra} are nests without gaps on separable Hilbert spaces. By a theorem of Larson \cite{Lar85} there is an invertible operator $R:\HH\to L^2[0,1]$ that maps the first nest onto the second one. The operator $RTR^{-1}$ has the required property.
\end{proof}

\begin{proposition}\label{prop:orbit}
Let $X$ be as in Theorem~\textup{\ref{thmA}}. For every $S\in\cQ(X)$ a typical $T\in\cQ(X)$ is not similar to any multiple $cS$, $c\in\C$, of $S$.
\end{proposition}

\begin{proof}
For a typical $T\in\cQ(X)$ the space $TX$ is dense in $X$ by Theorem~\ref{thmA} and Lemma~\ref{lem:interval}. So we may assume that $S$ has infinite rank. For $T\in\cK(X)$ and $l\ge1$ let $a_l(T)$ be the distance of $T$ from the set of all operators whose rank is less than $l$. This set is closed. So $a_l(S)>0$ for all $l$. Since $|a_l(T)-a_l(T')|\le\|T-T'\|$, the sets
\[
\{T\in\cQ(X):a_l(T)<\tfrac1la_l(S)\text{ for some }l\ge j\}\qquad(j\ge1)
\]
are open in $\cQ(X)$. They contain all operators of finite rank in $\cQ(X)$, and so they are dense by Corollary~\ref{cor:nilp} and Lemma~\ref{lem:nilp1}. Therefore a typical $T\in\cQ(X)$ satisfies $a_l(T)<\frac1la_l(S)$ for infinitely many $l$. If $T=cRSR^{-1}$ with $c\in\C$ and an invertible operator $R$, then $c\ne0$, and $|c|a_l(S)\le\|R^{-1}\|\|R\|a_l(T)$ for all $l$, a contradiction.
\end{proof}

\section{Compact operators and prescribed eigenvalues}\label{sec:compact}

For a compact operator $T$ on a Banach space $X$ and an eigenvalue $\mu\ne0$ of $T$ let $G_\mu=\ran E_{\{\mu\}}(T)$. This space has finite dimension, the algebraic multiplicity of $\mu$.

\begin{lemma}\label{lem:synth}
Let $T\in\cK(X)$, and let $r_j\to0$ be positive numbers that are not the modulus of an eigenvalue of $T$, such that $E_{r_j}(T)x\to x$ for all $x\in X$. Let $\Sigma$ be the set of the nonzero eigenvalues of $T$. Then $M\mapsto(M\cap G_\mu)_{\mu\in\Sigma}$ is an isomorphism of $\Lat T$ onto $\prod_{\mu\in\Sigma}\Lat(T|_{G_\mu})$, and every $M\in\Lat T$ is the closed linear span of the spaces $M\cap G_\mu$, $\mu\in\Sigma$.
\end{lemma}

\begin{proof}
Let $M\in\Lat T$. The complement of $\sigma(T)$ is connected. So $(\lambda-T)^{-1}M\subseteq M$ for all $\lambda\notin\sigma(T)$, since this is true for $|\lambda|>\|T\|$. Hence $E_{\{\mu\}}(T)M\subseteq M\cap G_\mu$ for all $\mu\in\Sigma$. If $x\in M$, then $x$ is the limit of the vectors $E_{r_j}(T)x=\sum_{|\mu|>r_j}E_{\{\mu\}}(T)x$. This proves the last statement. Now let $M_\mu\in\Lat(T|_{G_\mu})$ for $\mu\in\Sigma$, and let $M$ be the closed linear span of these spaces. Then $M\in\Lat T$. The projection $E_{\{\mu\}}(T)$ is the identity on $M_\mu$ and $0$ on $M_{\mu'}$ for $\mu'\ne\mu$. So it maps $M$ into $M_\mu$, and $M\cap G_\mu=M_\mu$. Therefore the map in the lemma is bijective, and it is clear that it and its inverse preserve the order.
\end{proof}

We consider separable infinite-dimensional Banach spaces $X$ with the following property.
\begin{enumerate}[label=(P)]
\item\label{P} There is a constant $C\ge1$ such that for all finite sets $F\subset X$, $F'\subset X^*$ and every $\varepsilon>0$ there is a projection $P$ of finite rank on $X$ with $\|P\|\le C$, $\|Px-x\|<\varepsilon$ for $x\in F$ and $\|P^*f-f\|<\varepsilon$ for $f\in F'$.
\end{enumerate}
The spaces $\ell^p$ and $L^p[0,1]$, $1\le p<\infty$, and $c_0$ have this property with $C=1$. For $c_0$ and for $1<p<\infty$ this is clear; see Section~\ref{sec:nilp}. For $p=1$ the projections in the proof of Lemma~\ref{lem:nilp1} have the required properties. If $X$ has the property~\ref{P}, $T\in\cK(X)$, $F\subset X$ is finite and $\varepsilon>0$, then there is a projection $P$ of finite rank with $\|P\|\le C$, $\|T-PTP\|<\varepsilon$ and $\|Px-x\|<\varepsilon$ for $x\in F$, since the images of the unit balls under $T$ and $T^*$ are relatively compact. Let $\{h_i:i\ge1\}$ be a dense subset of $X$.

\begin{theorem}\label{thm:P}
Let $X$ be a separable infinite-dimensional Banach space with the property~\textup{\ref{P}}. A typical $T\in\cK(X)$ has the properties in Theorem~\textup{\ref{thmB}}.
\end{theorem}

\begin{proof}
For $n\ge1$ let $\cU_n$ be the set of all $T\in\cK(X)$ for which there is $r\in(0,\frac1n)$ such that $T$ has no eigenvalue of modulus $r$, all eigenvalues $\mu$ of $T$ with $|\mu|>r$ have the algebraic multiplicity $1$, and $\|E_r(T)\|<C+1$ and $\|E_r(T)h_i-h_i\|<\frac1n$ for $i\le n$. This set is open, because for fixed $r$ the projections $E_r(T')$ and the simple eigenvalues of modulus greater than $r$ depend continuously on $T'$ in a neighbourhood of $T$. We show that $\cU_n$ is dense. Let $T_0\in\cK(X)$ and $\varepsilon>0$. There is a projection $P$ of finite rank with $\|P\|\le C$, $\|T_0-PT_0P\|<\varepsilon$ and $\|Ph_i-h_i\|<\frac1n$ for $i\le n$. The operators on $PX$ whose eigenvalues are different from $0$ and pairwise different are dense in $\cB(PX)$. Let $B$ be such an operator whose distance from the restriction of $PT_0P$ to $PX$ is less than $\varepsilon/C$, and let $T=BP$. If $r\in(0,\frac1n)$ is smaller than the moduli of all eigenvalues of $B$, then $E_r(T)=P$. So $T\in\cU_n$, and $\|T-T_0\|<2\varepsilon$.

Let $T\in\bigcap_n\cU_n$. For the corresponding numbers $r_n$ the projections $E_{r_n}(T)$ are uniformly bounded, and hence $E_{r_n}(T)x\to x$ for all $x\in X$. Since $X$ has infinite dimension, $T$ has infinitely many eigenvalues $\lambda_1,\lambda_2,\dots$ different from $0$, and all of them have the algebraic multiplicity $1$. So $G_{\lambda_i}=\C e_i$, and the theorem follows from Lemma~\ref{lem:synth}.
\end{proof}

This proves Theorem~\ref{thmB}. The sets $\cU_n$ are similar to the open sets that Herrero \cite{Her88} used for quasitriangular and biquasitriangular operators.

\begin{proof}[Proof of Theorem~\ref{thmC} for $I=\N$]
We may assume that $|\lambda_1|\ge|\lambda_2|\ge\cdots$. Let $\cU_n$ be the set of all $T\in\cK_\Lambda(X)$ for which there is $r\in(0,\frac1n)$ with $r\ne|\lambda_k|$ for all $k$, such that $\|E_r(T)\|<2$, $\|E_r(T)h_i-h_i\|<\frac1n$ for $i\le n$, and
\begin{equation}\label{eq:jordan}
(T-\lambda_k)^{m_k-1}E_{\{\lambda_k\}}(T)\ne0\qquad\text{for all }k\text{ with }|\lambda_k|>r .
\end{equation}
These sets are open in $\cK_\Lambda(X)$. Let $T\in\bigcap_n\cU_n$. By~\eqref{eq:jordan} the restriction of $T$ to $G_{\lambda_k}$ is similar to a Jordan block of size $m_k$ for all $k$, and so its invariant subspaces form a chain with $m_k+1$ elements. By Lemma~\ref{lem:synth} $\Lat T\cong\prod_kC_{m_k}$.

It remains to show that $\cU_n$ is dense. Let $T_0\in\cK_\Lambda(X)$ and $0<t\le\frac12$. Choose $\rho\in(0,\frac t{10})$ with $\rho\ne|\lambda_k|$ for all $k$, let $k_0$ be the number of all $k$ with $|\lambda_k|>\rho$, and let $u$ and $J$ be as in Proposition~\ref{prop:approx} for $T_0$, $F=\{h_1,\dots,h_n\}$ and $\eta=\frac1{2n}$. So $\|T_0-J_u\|<4t$, and the nonzero eigenvalues of $J$ are $\lambda_1,\dots,\lambda_{k_0}$ with the multiplicities $m_1,\dots,m_{k_0}$. We construct an operator in $\cU_n$ in three steps.

First we replace the eigenvalue $0$ of $J$ by numbers $\lambda_k$ with large $k$. Let $R$ be an invertible matrix with $\|R\|=1$ such that $RJR^{-1}$ is triangular, and choose $k_1\ge k_0$ with $\|R^{-1}\||\lambda_k|<\frac t2$ for all $k>k_1$. There is $k_2>k_1$ with $|\lambda_{k_2}|<\frac1n$ and $|\lambda_{k_2}|>|\lambda_{k_2+1}|$ for which $m_{k_1+1}+\dots+m_{k_2}$ is at least the algebraic multiplicity of the eigenvalue $0$ of $J$. We extend $u$ and add zeros to $J$ such that these two numbers are equal; then we replace $R$ by $R\oplus1$, which does not change the norms of $R$ and $R^{-1}$, since $\|R^{-1}\|\ge1$. Now we replace the zeros on the diagonal of $RJR^{-1}$ by the numbers $\lambda_{k_1+1},\dots,\lambda_{k_2}$, where each $\lambda_k$ is used $m_k$ times. So we get a matrix $J'$ with $\|J'-J\|\le\frac t2$, whose eigenvalues are the $\lambda_k$ with $k\le k_0$ or $k_1<k\le k_2$, with the multiplicities $m_k$. From the Jordan form of $J'$ we see that we can change $J'$ by a matrix of norm less than $\frac t2$ such that the eigenvalues and their multiplicities remain the same and every eigenvalue belongs to only one Jordan block. In the second step we take a further extension of $u$ and define an operator on the span of the new vectors that is, for every $k$ with $k_0<k\le k_1$, the matrix $\lambda_k+\tau N_k$ on $m_k$ of these vectors, where $N_k$ is a nilpotent Jordan block and $0<\tau<t$. In the third step we choose an infinite sequence of further unit vectors of the same kind, that is, vectors of the standard basis or normalized indicator functions of pairwise disjoint sets, and an operator for which they are eigenvectors, such that each $\lambda_k$ with $k>k_2$ appears $m_k$ times as an eigenvalue. The sum $T$ of these three operators, each of which is $0$ on the vectors that belong to the others, is compact, it belongs to $\cK_\Lambda(X)$, and since $|\lambda_k|<\frac t{10}$ for $k>k_0$, we have $\|T-T_0\|<4t+t+2t+t=8t$. For $r\in(|\lambda_{k_2+1}|,|\lambda_{k_2}|)$ the projection $P=E_r(T)$ is the projection of norm $1$ that belongs to the system of all vectors in the first two steps. Since it extends $u$, we have $\|Ph_i-h_i\|=\|(P-1)(h_i-P_uh_i)\|<\frac1n$ for $i\le n$. So $T\in\cU_n$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thmC} for $I=\{1,\dots,N\}$]
For $T\in\cK_\Lambda(X)$ let $E(T)=\sum_{n\le N}E_{\{\lambda_n\}}(T)$ and $K(T)=\ker E(T)$. The restriction of $T$ to $K(T)$ is quasinilpotent, and $X$ is the direct sum of $K(T)$ and of the spaces $G_{\lambda_n}$. As in the proof of Lemma~\ref{lem:synth} the elements of $\Lat T$ are invariant under the projections $E_{\{\lambda_n\}}(T)$. Hence
\[
\Lat T\cong\prod_{n\le N}\Lat(T|_{G_{\lambda_n}})\times\Lat(T|_{K(T)}) .
\]
Let $\mathcal T$ be the set of all $T\in\cK_\Lambda(X)$ with $(T-\lambda_n)^{m_n-1}E_{\{\lambda_n\}}(T)\ne0$ for $n\le N$ and $\Lat(T|_{K(T)})\cong[0,1]$. For $T\in\mathcal T$ the lattice $\Lat T$ is isomorphic to the lattice in Theorem~\ref{thmC}. We show that $\mathcal T$ is a dense $G_\delta$ subset of $\cK_\Lambda(X)$. The spaces $K(T)$ have finite codimension in $X$, and so they are isomorphic to $X$, because $X\cong X\oplus\ell^p\cong X\oplus\C$ and closed subspaces of the same finite codimension are isomorphic to each other. Therefore Theorem~\ref{thmA} is also true for these spaces.

Let $T_*\in\cK_\Lambda(X)$ and $K_*=K(T_*)$. For $T\in\cK_\Lambda(X)$ let $R_T=E(T_*)E(T)+(1-E(T_*))(1-E(T))$. This operator depends continuously on $T$, and $R_{T_*}=1$. So there is an open neighbourhood $\mathcal O$ of $T_*$ in $\cK_\Lambda(X)$ such that $R_T$ is invertible for $T\in\mathcal O$ and maps $K(T)$ onto $K_*$. For $T\in\mathcal O$ the operator $T^\sharp=R_TTR_T^{-1}|_{K_*}$ belongs to $\cQ(K_*)$, it depends continuously on $T$, and $\Lat T^\sharp\cong\Lat(T|_{K(T)})$. By Theorem~\ref{thmA} for $K_*$ the set $\mathcal T\cap\mathcal O$ is a $G_\delta$ set. Since $\cK_\Lambda(X)$ is separable, it is covered by countably many such sets $\mathcal O_i$, and $\mathcal T=\bigcap_i\bigl((\mathcal T\cap\mathcal O_i)\cup(\cK_\Lambda(X)\setminus\mathcal O_i)\bigr)$ is a $G_\delta$ set. Finally let $T_0\in\cK_\Lambda(X)$. By Theorem~\ref{thmA} there are $S\in\cQ(K(T_0))$ with $\Lat S\cong[0,1]$ arbitrarily close to $T_0|_{K(T_0)}$, and on $\ran E(T_0)$ there are operators arbitrarily close to $T_0|_{\ran E(T_0)}$ with the same eigenvalues and multiplicities for which every eigenvalue belongs to only one Jordan block. The direct sums of such operators with respect to the decomposition $X=\ran E(T_0)+K(T_0)$ belong to $\mathcal T$. So $\mathcal T$ is dense.
\end{proof}

\section{Pairs of compact operators}\label{sec:pairs}

In this section $X$ is one of the spaces $\ell^p$ and $L^p[0,1]$ with $1<p<\infty$, and $\cX$ is $\cK(X)$ or one of the spaces $\cK_\Lambda(X)$.

\begin{lemma}\label{lem:move}
Let $F\ne0$ and $M\ne X$ be closed subspaces of $X$. The set of all $S\in\cX$ with $SF\not\subseteq M$ is open and dense in $\cX$.
\end{lemma}

\begin{proof}
It is clear that the set is open. Let $S_0\in\cX$ with $S_0F\subseteq M$. We may assume that $S_0\ne0$: if $0\in\cX$, then $\cX$ contains the operators $c\,x\otimes f$ with $c>0$, $x\ne0$, $f\ne0$ and $f(x)=0$, and they converge to $0$ as $c\to0$. Since $S_0$ is compact and $\dim X=\infty$, $S_0$ is not a multiple of $1$. Let $x\in F$ and $f\in X^*$ with $x\ne0$, $f\ne0$ and $f|_M=0$. We claim that there are $x'\in X$ and $f'\in X^*$, both different from $0$, with $f'(x')=f(x)$ and $f'(S_0x')\ne0$. Suppose that this is false. If $f(x)=0$, then $S_0x'$ is annihilated by all $f'$ with $f'(x')=0$. So every $x'\ne0$ is an eigenvector of $S_0$, and $S_0$ is a multiple of $1$. If $f(x)\ne0$, then $f'(S_0x')=0$ for all $x'$ and $f'$ with $f'(x')\ne0$, since we can multiply $x'$ by a number. By continuity this is true for all $x'$ and $f'$, and $S_0=0$. In both cases we have a contradiction.

Let $W=\ker f\cap\ker f'$. Choose a finite-dimensional subspace $X_0$ of $X$ that contains $x$ and $x'$ with $X=X_0+W$, and a closed subspace $W_0$ of $W$ such that $X$ is the direct sum of $X_0$ and $W_0$. The functionals $f$ and $f'$ do not vanish on $X_0$, $x$ and $x'$ are different from $0$, and $f(x)=f'(x')$. So there is an invertible operator $U_0$ on $X_0$ with $U_0x=x'$ and $f'\circ U_0=f$ on $X_0$. Let $U$ be $U_0$ on $X_0$ and the identity on $W_0$. Then $Ux=x'$, $f'\circ U=f$, and $U=e^B$ for an operator $B$ of finite rank. The function $\theta\mapsto f(e^{-\theta B}S_0e^{\theta B}x)$ is analytic on $\C$, and at $\theta=1$ it has the value $f'(S_0x')\ne0$. So there are arbitrarily small $\theta>0$ for which it is different from $0$. For such $\theta$ the operator $S=e^{-\theta B}S_0e^{\theta B}$ belongs to $\cX$ and satisfies $f(Sx)\ne0$, and $S\to S_0$ in norm as $\theta\to0$.
\end{proof}

\begin{lemma}\label{lem:countable}
For a typical $T\in\cX$ there is a countable set $\mathcal P$ of pairs $(F,M)$ of closed subspaces of $X$ with $F\ne0$ and $M\ne X$ such that every nontrivial $L\in\Lat T$ satisfies $F\subseteq L\subseteq M$ for some $(F,M)\in\mathcal P$.
\end{lemma}

\begin{proof}
Let $\Lat T$ be isomorphic to the lattice in Theorem~\ref{thmB} or~\ref{thmC}. It is sufficient to show that this lattice has a countable subset $\mathcal D$ such that every element different from the least one, $0$, is greater than or equal to an element $p\ne0$ of $\mathcal D$, and every element different from the greatest one, $1$, is less than or equal to an element $q\ne1$ of $\mathcal D$. In a product of finite chains we can take the elements $p$ for which one coordinate is the second element of the chain and all others are $0$, and the elements $q$ for which one coordinate is the second to last element of the chain and all others are $1$; in the lattice of all subsets of $\N$ these are the sets with one element and their complements. If there is an additional factor $[0,1]$, we need also the elements with the coordinate $\frac1j$, $j\ge2$, in $[0,1]$ and $0$ elsewhere, and those with the coordinate $1-\frac1j$ in $[0,1]$ and $1$ elsewhere.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thmD}]
Let $\mathcal T$ be the set of all $(T_1,T_2)\in\cX_1\times\cX_2$ for which $T_1$ and $T_2$ have no common nontrivial closed invariant subspace. Let $\mathcal S$ be the set of all products $T_{i_1}\cdots T_{i_k}$ with $k\ge1$ and $i_1,\dots,i_k\in\{1,2\}$. We claim that $(T_1,T_2)\notin\mathcal T$ if and only if there are $x\in X$ and $f\in X^*$, both different from $0$, with $f(Sx)=0$ for all $S\in\mathcal S$. If $M$ is a common nontrivial closed invariant subspace, we can take $x\in M$ and $f$ with $f|_M=0$. Conversely, let $x$ and $f$ be given, and let $M$ be the closed linear span of all $Sx$, $S\in\mathcal S$. It is a common invariant subspace, and it is contained in the kernel of $f$. So $M\ne X$. If $M=0$, then $T_1x=T_2x=0$, and $\C x$ is a common nontrivial invariant subspace. This proves the claim. Let $\{h_i\}$ be a dense subset of $X\setminus\{0\}$. For given $x$ and $f$ as in the claim there are $i,j,m\ge1$ with
\[
\|x-h_i\|\le\tfrac12\|h_i\|,\qquad\|f\|\le m,\qquad|f(h_j)|\ge\tfrac1m,
\]
and these conditions imply that $x\ne0$ and $f\ne0$. Since $X$ is reflexive, we see as in the proof of Lemma~\ref{lem:closed} that for fixed $i,j,m$ the set of all $(T_1,T_2)$ for which there are such $x$ and $f$ with $f(Sx)=0$ for all $S\in\mathcal S$ is closed. So $\mathcal T$ is a $G_\delta$ set.

Let $T_1\in\cX_1$ be as in Lemma~\ref{lem:countable}, with the set $\mathcal P$. By Lemma~\ref{lem:move} and Baire's theorem the set of all $T_2\in\cX_2$ with $T_2F\not\subseteq M$ for all $(F,M)\in\mathcal P$ is dense in $\cX_2$. For these $T_2$ we have $(T_1,T_2)\in\mathcal T$: if $L$ is a common nontrivial closed invariant subspace and $F\subseteq L\subseteq M$ with $(F,M)\in\mathcal P$, then $T_2F\subseteq T_2L\subseteq L\subseteq M$, a contradiction. Hence $\mathcal T$ is dense in $\cX_1\times\cX_2$.

For the last statement of the theorem let $\mathcal A\subseteq\cK(X)$ be a closed subalgebra without nontrivial closed invariant subspaces, and $\mathcal A\ne0$. We show that $\mathcal A=\cK(X)$; this is well known. Let $0\ne K\in\mathcal A$. By Lomonosov's lemma \cite{Lom73} there is $A_0\in\mathcal A$ such that $1$ is an eigenvalue of $A=A_0K\in\mathcal A$; see also \cite{RR73}. The Riesz projection $E$ of $A$ for $\{1\}$ is a limit of polynomials in $A$ without constant term. So $E\in\mathcal A$. The algebra $E\mathcal AE$ acts on the space $EX$ of finite dimension without nontrivial invariant subspaces, because for $0\ne x\in EX$ the space $\mathcal Ax$ is dense in $X$. By Burnside's theorem it contains all operators on $EX$. Hence $\mathcal A$ contains an operator $x\otimes f$ with $x\ne0$ and $f\ne0$, and all operators $Cx\otimes(f\circ D)$ with $C,D\in\mathcal A$. The vectors $Cx$ are dense in $X$, and since $X$ is reflexive and $\mathcal A$ has no nontrivial closed invariant subspaces, the functionals $f\circ D$ are dense in $X^*$. So $\mathcal A$ contains all operators of rank one, and they span a dense subspace of $\cK(X)$.
\end{proof}

\section{Positive operators and Volterra integral operators}\label{sec:positive}

In this section $X=L^p[0,1]$ with $1<p<\infty$. Sets are identified if they agree up to a null set. Let $\cK^+$ be the set of all positive operators in $\cK(X)$, and let $\cQ^+=\cQ(X)\cap\cK^+$. These sets are closed in $\cK(X)$.

\begin{lemma}\label{lem:bands}
For every $T\in\cQ^+$ there are measurable sets $E_s\subseteq[0,1]$, $0\le s\le1$, with $|E_s|=s$ and $E_s\subseteq E_{s'}$ for $s\le s'$, such that all bands $L^p(E_s)$ are invariant under $T$.
\end{lemma}

\begin{proof}
Let $\NN$ be a maximal chain in the ordered set of all invariant bands of $T$. By its maximality it contains $0$ and $X$ and is closed under intersections and closed linear spans. So the numbers $|E|$, $L^p(E)\in\NN$, form a closed subset of $[0,1]$ that contains $0$ and $1$, and it is sufficient to show that there are no $L^p(E)\subsetneq L^p(E')$ in $\NN$ without elements of $\NN$ between them. Suppose that there are such bands. The operator $S$ on $L^p(E'\setminus E)$ that maps $f$ to $1_{E'\setminus E}Tf$ is positive and compact. It is quasinilpotent, because it is similar to the operator that $T$ induces on $L^p(E')/L^p(E)$, and every nonzero eigenvalue of this operator is an eigenvalue of $T$. By de Pagter's theorem \cite{dP86} $S$ has a nontrivial invariant band $L^p(E'')$. Then $L^p(E\cup E'')$ is invariant under $T$ and lies strictly between $L^p(E)$ and $L^p(E')$, in contradiction to the maximality of $\NN$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thmE}\ref{E1}]
By Theorem~\ref{thmA} the set of all $T\in\cQ^+$ with $\Lat T\cong[0,1]$ is a $G_\delta$ subset of $\cQ^+$. Let $T$ be such an operator, and let $E_s$ be as in Lemma~\ref{lem:bands}. Let $M\in\Lat T$, and let $s$ be the supremum of all $s'$ with $L^p(E_{s'})\subseteq M$. Then $L^p(E_s)\subseteq M$. For $s'>s$ we have $M\subseteq L^p(E_{s'})$, since $\Lat T$ is a chain. Hence $M=L^p(E_s)$. So all elements of $\Lat T$ are bands.

It remains to show that the set is dense in $\cQ^+$. Let $T\in\cQ^+$ and $\varepsilon>0$, and let $E_s$ be as in Lemma~\ref{lem:bands}. For $n\ge1$ let $B_i=E_{i/n}\setminus E_{(i-1)/n}$, $1\le i\le n$, and let $\Delta_i$ be the multiplication by $1_{B_i}$. Since the bands $L^p(E_{j/n})$ are invariant, $\Delta_iT\Delta_j=0$ for $i>j$. We claim that for large $n$ the operator $T'=\sum_{i<j}\Delta_iT\Delta_j$ satisfies $\|T-T'\|<\varepsilon$. We have $T-T'=\sum_i\Delta_iT\Delta_i$, and the norm of this operator is $\max_i\|\Delta_iT\Delta_i\|$. If the claim were false, there would be infinitely many $n$ and $i_n\le n$ such that the corresponding projections $\Delta^{(n)}$ satisfy $\|\Delta^{(n)}T\|\ge\varepsilon$. But the measure of $B_{i_n}$ is $\frac1n$. So $\Delta^{(n)}f\to0$ for all $f\in X$, and $\|\Delta^{(n)}T\|\to0$, since $T$ is compact, a contradiction. The operator $T'$ is positive. We divide every $B_i$ into $l$ sets of measure $\frac1{nl}$. Let $D_1,\dots,D_N$, $N=nl$, be all these sets, in such an order that the subsets of $B_i$ come after the subsets of $B_{i'}$ if $i<i'$. Let $u_i=|D_i|^{-1/p}1_{D_i}$, let $u_i'(f)=|D_i|^{-1/q}\int_{D_i}f$, and let $P=\sum_iu_i\otimes u_i'$ be the conditional expectation. If $l$ is sufficiently large and the sets are suitably chosen, then $\|T'-PT'P\|<\varepsilon$. We have $PT'P=\sum_{i,j}\tau_{ij}u_i\otimes u_j'$ with $\tau_{ij}=u_i'(T'u_j)\ge0$, and $\tau_{ij}=0$ unless $D_i\subseteq B_k$ and $D_j\subseteq B_{k'}$ with $k<k'$. So the matrix $(\tau_{ij})$ is strictly lower triangular. We replace the zeros among the entries $\tau_{i+1,i}$ by small positive numbers and obtain a matrix $J$ with nonnegative entries, $J^N=0\ne J^{N-1}$, and an operator $T_0=\sum_{i,j}J_{ij}\,u_i\otimes u_j'$ with $\|T-T_0\|<3\varepsilon$. We identify $L^p(D_i)$ with $L^p([0,\frac1N])$ by a measure preserving bijection. Then $T_0$ becomes the operator $(w\otimes w')\otimes J$ in Section~\ref{sec:quasi}, with $N$ instead of $n$, and by~\eqref{eq:Ac} it is the limit of the operators $cV_I\otimes1+(w\otimes w')\otimes J$, $c\to0$. These operators are positive, and they are similar to $cV$. So the lattices of their invariant subspaces are isomorphic to $[0,1]$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thmE}\ref{E2}]
Let $\cU_n$ be the open sets in the proof of Theorem~\ref{thm:P} for $X$ and $C=1$. We show that $\cU_n\cap\cK^+$ is dense in $\cK^+$. Let $T_0\in\cK^+$ and $\varepsilon>0$, let $D_1,\dots,D_N$ be the intervals of length $\frac1N$ in $[0,1]$, and let $u_i$, $u_i'$ and $P$ be as above. If $N$ is sufficiently large, then $\|T_0-PT_0P\|<\varepsilon$ and $\|Ph_i-h_i\|<\frac1n$ for $i\le n$. The entries of the matrix $(\beta_{ij})$ with $PT_0P=\sum_{i,j}\beta_{ij}u_i\otimes u_j'$ are nonnegative. The set of the real $N\times N$ matrices with a nonzero determinant and pairwise different eigenvalues is the complement of the set of zeros of a nonzero polynomial. So it contains matrices $(\beta'_{ij})$ with $\beta'_{ij}>\beta_{ij}$ arbitrarily close to $(\beta_{ij})$. For the operator $T=\sum_{i,j}\beta'_{ij}\,u_i\otimes u_j'\in\cK^+$ and small $r>0$ we have $E_r(T)=P$, and hence $T\in\cU_n$. So a typical $T\in\cK^+$ belongs to $\bigcap_n\cU_n$ and has the properties in Theorem~\ref{thmB}.

Let $\Psi$ be the set of all measurable functions $\psi:[0,1]\to[0,1]$, with the weak* topology of $L^\infty[0,1]$, in which it is compact and metrizable. For $\psi\in\Psi$ let $M_\psi$ be the operator of multiplication by $\psi$ on $X$. If $\psi_j\to\psi$ in $\Psi$, then $M_{\psi_j}f\to M_\psi f$ weakly for all $f\in X$. Therefore, if $T_j\to T$ in $\cK(X)$ and $T_jM_{\psi_j}=M_{\psi_j}T_jM_{\psi_j}$ for all $j$, then $T_jM_{\psi_j}f\to TM_\psi f$ in norm for all $f\in X$, and it follows that $TM_\psi=M_\psi TM_\psi$. Suppose that this equation holds for some $\psi\in\Psi$ that is not equal to $0$ or $1$ almost everywhere. The range of $M_\psi$ is dense in $L^p(\{\psi>0\})$, and $\ker(1-M_\psi)=L^p(\{\psi=1\})$. So $T$ maps the first band into the second one. Both are invariant, the first one is not $0$, and the second one is not $X$. If both are trivial, then $T=0$. So in any case $T$ has a nontrivial invariant band. Conversely, if $L^p(E)$ is a nontrivial invariant band, then the equation holds for $\psi=1_E$. Since $\Psi\setminus\{0,1\}$ is a countable union of compact sets, the set of all $T\in\cK^+$ without nontrivial invariant bands is a $G_\delta$ set. It is dense: if $T\in\cK^+$, $\delta>0$ and $0<|E|<1$, and if $T'$ is the positive compact operator $f\mapsto Tf+\delta\int_0^1f(r)\,dr$, then $T'1_E\ge\delta|E|>0$ almost everywhere, and so $L^p(E)$ is not invariant under $T'$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thmE}\ref{E3}]
Let $p=2$. For $k\in L^2(\Delta)$ the operator $V_k$ is a Hilbert--Schmidt operator, and it is quasinilpotent; see \cite{GK70,RR73}. The norm of $V_k$ is at most the norm of $k$ in $L^2(\Delta)$. So the set of all $k$ with $V_k\in\cK_{\mathrm c}(X)$ is a $G_\delta$ set by Proposition~\ref{prop:gdelta}. The spaces in~\eqref{eq:volterra} are invariant under $V_k$. If $V_k\in\cK_{\mathrm c}(X)$, then $\Lat V_k$ is a chain, and as in the proof of~\ref{E1} it follows that $\Lat V_k$ consists of the spaces in~\eqref{eq:volterra}. We show that the set is dense. The kernels
\[
k_0(t,r)=n\sum_{i>j}\tau_{ij}1_{I_i}(t)1_{I_j}(r),\qquad I_i=[\tfrac{i-1}n,\tfrac in],
\]
with $n\ge1$ and complex numbers $\tau_{ij}$, $1\le j<i\le n$, are dense in $L^2(\Delta)$, and we may assume that $\tau_{i+1,i}\ne0$ for all $i$. For $c>0$ let $k_c(t,r)=k_0(t,r)+c$ if $0\le r\le t\le1$ and $t,r$ are in the same interval $I_i$, and $k_c(t,r)=k_0(t,r)$ for the other points of $\Delta$. Then $k_c\to k_0$ in $L^2(\Delta)$ as $c\to0$, and $V_{k_c}$ is the operator in~\eqref{eq:Ac} with $J=(\tau_{ij})$. It is similar to $cV$ and belongs to $\cK_{\mathrm c}(X)$.
\end{proof}

\section{Commutants and commuting pairs}\label{sec:remarks}

For $T\in\cB(X)$ let $\{T\}'$ be the algebra of all $S\in\cB(X)$ with $ST=TS$.

\begin{proposition}\label{prop:commutant}
Let $X$ be one of the spaces $\ell^p$ and $L^p[0,1]$ with $1<p<\infty$.
\begin{enumerate}[label=(\alph*)]
\item\label{com1} For a typical $T\in\cK(X)$ and $S\in\cB(X)$ the following statements are equivalent: $\Lat T\subseteq\Lat S$; $S\in\{T\}'$; $S$ is the limit of a sequence of polynomials in $T$ in the strong operator topology.
\item\label{com2} For a typical $T\in\cQ(X)$ the algebra $\{T\}'$ is commutative, for every $S\in\{T\}'$ the operator $TST$ is the limit in norm of polynomials in $T$, and all closed invariant subspaces of $T$ are invariant under all elements of $\{T\}'$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $T\in\bigcap_n\cU_n$ with the sets $\cU_n$ in the proof of Theorem~\ref{thm:P}, and let $e_i$ and $r_n$ be as there. If $S\in\{T\}'$, then $S$ leaves $\ker(T-\lambda_i)=\C e_i$ invariant for all $i$, and this is also true if $\Lat T\subseteq\Lat S$. Now suppose that $Se_i=s_ie_i$ for all $i$. Then the operators $SE_{r_n}(T)=\sum_{|\lambda_i|>r_n}s_iE_{\{\lambda_i\}}(T)$ converge to $S$ strongly. By Runge's theorem the projections $E_{\{\lambda_i\}}(T)$ are limits in norm of polynomials in $T$. So $S$ is a limit of a sequence of polynomials in $T$, and then it is clear that $S\in\{T\}'$ and $\Lat T\subseteq\Lat S$.

(b) The closed unit ball $\cB_1$ of $\cB(X)$ is compact and metrizable for the weak operator topology. For $l\ge1$ let $\mathcal Z_l$ be the set of all $T\in\cQ(X)$ for which there is $S\in\cB_1\cap\{T\}'$ such that $\|TST-g(T)\|\ge\frac1l$ for all polynomials $g$. This set is closed. Indeed, let $T_n\to T$ in $\cQ(X)$ and $S_n\to S$ in $\cB_1$. Then $T_nS_nx\to TSx$ in norm and $S_nT_nx\to STx$ weakly for all $x\in X$, and $T_nS_nT_n\to TST$ in norm, since $T$ maps the unit ball onto a relatively compact set. The set $\mathcal Z_l$ does not contain any of the operators $T=J_u$ in Corollary~\ref{cor:nilp}: if $S\in\{T\}'$ and $P=P_u$, then the restriction of $PSP$ to $PX$ commutes with that of $T$, which is a nilpotent operator with only one Jordan block. So it is $g(T)$ for a polynomial $g$, and $TST=T(PSP)T=T^2g(T)$. Hence the complement of $\mathcal Z_l$ in $\cQ(X)$ is open and dense. Let $T\in\cQ(X)$ be an operator that belongs to all these complements and for which $\Lat T\cong[0,1]$. This is typical. By Lemma~\ref{lem:interval} $T\in\cK_{\mathrm c}(X)$. For $M=\ker T\in\Lat T$ this gives $\ker T=\overline{TM}=0$. So $T$ is injective. If $S,S'\in\{T\}'$, then $T^2S=TST$ and $T^2S'$ are limits of polynomials in $T$. So they commute, and $T^4(SS'-S'S)=0$. Hence $SS'=S'S$. If $M\in\Lat T$, then $S$ maps $T^2M$ into $M$, because $ST^2=TST$ is a limit of polynomials in $T$, and $T^2M$ is dense in $M$.
\end{proof}

By Theorem~\ref{thmD} two typical compact operators have no common nontrivial closed invariant subspace. For operators that commute with each other the situation is different.

\begin{proposition}\label{prop:commuting}
Let $\HH$ be a separable infinite-dimensional Hilbert space. Let $\cX$ be the closure in $\cK(\HH)\times\cK(\HH)$ of the set of all pairs of commuting operators of finite rank, and let $\cX_0$ be the closure of the set of all pairs of commuting nilpotent operators of finite rank.
\begin{enumerate}[label=(\alph*)]
\item\label{cp1} For a typical pair $(T_1,T_2)\in\cX$ the operators $T_1$ and $T_2$ have the same eigenvectors and the properties in Theorem~\textup{\ref{thmB}}. So $\Lat T_1=\Lat T_2$, and this lattice is isomorphic to the lattice of all subsets of $\N$.
\item\label{cp2} For a typical pair $(T_1,T_2)\in\cX_0$ we have $\Lat T_1=\Lat T_2\cong[0,1]$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $(A,B)$ be a pair of commuting operators of finite rank, and let $P$ be an orthogonal projection of finite rank whose range contains the ranges of $A,B,A^*,B^*$ and vectors that are close to given vectors $h_1,\dots,h_n$. Then $A=PAP$ and $B=PBP$. We regard $A$ and $B$ as matrices.

(a) By a theorem of Motzkin and Taussky \cite{MT55} the variety of the pairs of commuting matrices of a given size is irreducible. So the pairs for which each of the two matrices has pairwise different nonzero eigenvalues are dense in it. Let $\cU_n$ be the sets in the proof of Theorem~\ref{thm:P} for $\HH$. It follows that $\{(T_1,T_2)\in\cX:T_1,T_2\in\cU_n\}$ is an open dense subset of $\cX$ for every $n$. If $(T_1,T_2)$ belongs to all these sets, then $T_1$ and $T_2$ have the properties in Theorem~\ref{thmB}, and they commute. Let $e_1,e_2,\dots$ be the eigenvectors of $T_1$. Since $T_2$ leaves $\C e_i$ invariant, they are eigenvectors of $T_2$. The kernel of $T_2$ is $0$, since it is a closed invariant subspace that does not contain an eigenvector for a nonzero eigenvalue. So $\Lat T_2$ contains the lattice $\Lat T_1$ of all closed linear spans of subsets of $\{e_i\}$. Since the eigenvalues of $T_2$ are simple and the $e_i$ span a dense subspace, $T_2$ has no further eigenvectors up to multiples, and $\Lat T_1=\Lat T_2$.

(b) By a theorem of Baranovsky \cite{Bar01} the variety of the pairs of commuting nilpotent $n\times n$ matrices is irreducible. So for $n\ge2$ the pairs for which both matrices have only one Jordan block are dense in it. These are the pairs $(J,g(J))$ with $J^n=0\ne J^{n-1}$ and a polynomial $g$ with $g(0)=0\ne g'(0)$. Hence the corresponding pairs $(A,g(A))$, where $A$ is $J$ on $P\HH$ and $0$ on $(P\HH)^\perp$, are dense in $\cX_0$. By Proposition~\ref{prop:dense} there are operators $A_j\to A$ that are similar to $V$, and by Corollary~\ref{cor:nilp} $(A_j,g(A_j))\in\cX_0$. We have $\Lat g(A_j)=\Lat A_j$, because $A_j=f(g(A_j))$ for a function $f$ that is holomorphic near $0$ with $f(0)=0$. So the pairs $(T_1,T_2)\in\cX_0$ with $T_1,T_2\in\cK_{\mathrm c}(\HH)$ form a dense $G_\delta$ set, by Proposition~\ref{prop:gdelta} and Lemma~\ref{lem:interval}. Let $\mathcal Z_l$ be the sets in the proof of Proposition~\ref{prop:commutant}. Since $A\notin\mathcal Z_l$ for the operators $A$ above, the pairs $(T_1,T_2)\in\cX_0$ with $T_1\notin\mathcal Z_l$ form an open dense set for every $l$. So for a typical pair $(T_1,T_2)\in\cX_0$ the lattices $\Lat T_1$ and $\Lat T_2$ are isomorphic to $[0,1]$, and as in the proof of Proposition~\ref{prop:commutant}\ref{com2} every $M\in\Lat T_1$ is invariant under $T_2\in\{T_1\}'$. So $\Lat T_1\subseteq\Lat T_2$. Let $M\in\Lat T_2$, and let $L$ be the closed linear span of all elements of $\Lat T_1$ that are contained in $M$. Since $\Lat T_2$ is a chain, all $N\in\Lat T_1$ with $N\not\subseteq L$ contain $M$. Since $\Lat T_1\cong[0,1]$, $L$ is the intersection of these $N$, or $L=\HH$. So $M=L\in\Lat T_1$.
\end{proof}

\begin{question}
Let $\HH$ be a separable infinite-dimensional Hilbert space. Is every pair of commuting compact operators on $\HH$ a limit in norm of pairs of commuting operators of finite rank?
\end{question}

\begin{question}
What is $\Lat T$ for a typical compact quasinilpotent operator $T$ on other separable Banach spaces, for example on $C[0,1]$?
\end{question}

\begin{remark}[Schatten classes]
Let $\HH$ be a separable infinite-dimensional Hilbert space and $1<p<\infty$. Theorem~\ref{thmA} is also true for the set $\cQ(\HH)\cap\cS_p$ with the norm of the Schatten class $\cS_p$. The sets in Section~\ref{sec:closed} are closed for this finer topology, too. For the density let $T\in\cQ(\HH)\cap\cS_p$, let $P$ be an orthogonal projection of finite rank, and let $\lambda_1,\lambda_2,\dots$ be the eigenvalues of $PTP$, ordered by their moduli. If $P\to1$ strongly, then $PTP\to T$ in $\cS_p$, and $\lambda_i\to0$ for every $i$. By Weyl's inequality $|\lambda_i|^p\le\bigl(\prod_{j\le i}s_j(T)^p\bigr)^{1/i}$, where $s_j(T)$ are the singular numbers of $T$, and by Carleman's inequality the sum of the right sides over all $i$ is at most $\mathrm e\sum_js_j(T)^p<\infty$. Hence $\sum_i|\lambda_i|^p\to0$. So if we replace the diagonal entries of a triangular matrix of $PTP$ by $0$, we get a nilpotent operator of finite rank that is close to $T$ in $\cS_p$. The operator $cV_I\otimes1$ in~\eqref{eq:Ac} converges to $0$ in $\cS_p$, since $V_I\in\cS_p$ for $p>1$. The proof of Theorem~\ref{thmB} works in $\cS_p$ for $1\le p<\infty$, since $PTP\to T$ in $\cS_p$.
\end{remark}

A result in a similar direction is \cite[Theorem~8.2]{Tom26e}. For a given completely distributive lattice $\mathcal L$ of subspaces of a Banach space it describes the invariant subspaces of a typical element of a Banach space of compact operators that leave all elements of $\mathcal L$ invariant.

\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full
responsibility for its content.

\bibliographystyle{amsplain}

\begin{thebibliography}{10}

\bibitem{AS54}
N.~Aronszajn and K.~T. Smith, \emph{Invariant subspaces of completely
  continuous operators}, Ann. of Math. (2) \textbf{60} (1954), 345--350.

\bibitem{Bar01}
V.~Baranovsky, \emph{The variety of pairs of commuting nilpotent matrices is
  irreducible}, Transform. Groups \textbf{6} (2001), no.~1, 3--8.

\bibitem{dP86}
B.~de~Pagter, \emph{Irreducible compact operators}, Math. Z. \textbf{192}
  (1986), 149--153.

\bibitem{Don57}
W.~F. Donoghue, Jr., \emph{The lattice of invariant subspaces of a completely
  continuous quasi-nilpotent transformation}, Pacific J. Math. \textbf{7}
  (1957), 1031--1035.

\bibitem{EM13}
Tanja Eisner and Tam{\'a}s M{\'a}trai, \emph{On typical properties of {H}ilbert
  space operators}, Israel J. Math. \textbf{195} (2013), 247--281.

\bibitem{Fon87}
Che-Kao Fong, \emph{Most normal operators are diagonal}, Proc. Amer. Math. Soc.
  \textbf{99} (1987), 671--672.

\bibitem{Gil25}
Valentin Gillet, \emph{Typical properties of positive contractions and the
  invariant subspace problem}, Positivity \textbf{29} (2025), no.~4, Paper No.
  48, 29 pp.

\bibitem{GK70}
I.~C. Gohberg and M.~G. Krein, \emph{Theory and applications of {V}olterra
  operators in {H}ilbert space}, Translations of Mathematical Monographs,
  vol.~24, American Mathematical Society, Providence, RI, 1970.

\bibitem{GMM21b}
S.~Grivaux, {\'E}.~Matheron, and Q.~Menet, \emph{Linear dynamical systems on
  {H}ilbert spaces: Typical properties and explicit examples}, vol. 269, Mem.
  Amer. Math. Soc., no. 1315, American Mathematical Society, Providence, RI,
  2021.

\bibitem{GMM21a}
Sophie Grivaux, {\'E}tienne Matheron, and Quentin Menet, \emph{Does a typical
  $\ell_p$-space contraction have a non-trivial invariant subspace?}, Trans.
  Amer. Math. Soc. \textbf{374} (2021), 7359--7410.

\bibitem{GMM26}
\bysame, \emph{Generic properties of $\ell_p$-contractions and similar operator
  topologies}, Israel J. Math. \textbf{275} (2026), 263--321.

\bibitem{Hal68}
P.~R. Halmos, \emph{Irreducible operators}, Michigan Math. J. \textbf{15}
  (1968), 215--223.

\bibitem{Her78a}
Domingo~A. Herrero, \emph{Almost every quasinilpotent {H}ilbert space operator
  is a universal quasinilpotent}, Proc. Amer. Math. Soc. \textbf{71} (1978),
  212--216.

\bibitem{Her78b}
\bysame, \emph{The {V}olterra operator is a compact universal quasinilpotent},
  Integral Equations Operator Theory \textbf{1} (1978), 580--588.

\bibitem{Her88b}
\bysame, \emph{Most quasidiagonal operators are not block-diagonal}, Proc.
  Amer. Math. Soc. \textbf{104} (1988), 845--851.

\bibitem{Her88}
\bysame, \emph{Most quasitriangular operators are triangular, most
  biquasitriangular operators are bitriangular}, J. Operator Theory \textbf{20}
  (1988), 251--267.

\bibitem{Kal57}
G.~K. Kalisch, \emph{On similarity, reducing manifolds, and unitary equivalence
  of certain {V}olterra operators}, Ann. of Math. (2) \textbf{66} (1957),
  481--494.

\bibitem{Lar85}
David~R. Larson, \emph{Nest algebras and similarity transformations}, Ann. of
  Math. (2) \textbf{121} (1985), 409--427.

\bibitem{Lom73}
V.~I. Lomonosov, \emph{Invariant subspaces for the family of operators which
  commute with a completely continuous operator}, Funct. Anal. Appl. \textbf{7}
  (1973), 213--214.

\bibitem{Mar70}
A.~S. Markus, \emph{The problem of spectral synthesis for operators with point
  spectrum}, Math. USSR-Izv. \textbf{4} (1970), 670--696.

\bibitem{MT55}
T.~S. Motzkin and Olga Taussky, \emph{Pairs of matrices with property {$L$}.
  {II}}, Trans. Amer. Math. Soc. \textbf{80} (1955), 387--401.

\bibitem{RR73}
Heydar Radjavi and Peter Rosenthal, \emph{Invariant subspaces}, Ergebnisse der
  Mathematik und ihrer Grenzgebiete, vol.~77, Springer, Berlin, 1973.

\bibitem{Tom26e}
T.~S. Tomar, \emph{Lattices of invariant subspaces of compact operators},
  Preprint, 2026; \url{https://doi.org/10.5281/zenodo.25645833}.

\end{thebibliography}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
% \MRhref is called by the amsart/book/proc definition of \MR.
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}